\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage{graphicx}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={The precision of refitting},
pdfauthor={Kunal Tyagi},pdfsubject={Bounded statistical queries and the value of one more round}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\R}{\mathbb R}

\newcommand{\op}{\mathrm{op}}
\newcommand{\eps}{\varepsilon}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\T}{\mathsf T}
\newcommand{\rank}{\operatorname{rank}}

\begin{document}\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries The precision of refitting\par}
\vspace{.44em}
{\large Quadratic statistical queries and the value of one follow-up\par}
\vspace{.55em}
{\normalsize Kunal Tyagi\quad\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}\par}
\smallskip
{\small 2 January 2027}
\end{center}

\begin{abstract}
Estimating the squared length of a mean can be much cheaper when one query may depend on the preceding answers. We study bounded statistical queries for features whose second moment is a contraction but whose maximum length can be large. The main application is the expected fraction of population error left by least-squares refitting on $k$ fresh examples. The design law and population moments are public. At $d\ge k\asymp\eps^{-3}$, fixed residual bound and tolerance $c\eps^2$, a single follow-up reduces exponential cost to order $\eps^{-2}$ randomized queries, the optimal cost even with exact answers. For $d\ge k$ we characterize deterministic and randomized log query counts up to constants throughout the guaranteed feasible range under absolute tolerance, and for variance-sensitive queries when $B$ grows at most polynomially in $1/\eps$. When $k\gtrsim B^2d\log(2d/\eps)/\eps$, a public feature of dimension $d$ approximates the entire expected fitted gain. A family of rare design scales determines the precision needed for any number of such queries. It incurs a logarithmic cost absent in a single-scale comparison. For absolute tolerance we give the total variation modulus and quantify how the residual bound changes the exponent.
\end{abstract}

\section{How much does one follow-up buy?}

Suppose the input marginal and a fitted population model are public. A data holder will release bounded averages about labeled examples with a guaranteed error tolerance. An analyst asks how much smaller the expected \emph{training} error would be if the model were refit to a fresh sample. Knowing the population optimum and its loss is insufficient. The missing quantity is a quadratic functional.

\smallhead{The general problem.}
Let $X$ have a known law on a standard Borel space. A known measurable feature map $\psi(X)\in\R^r$ satisfies
\[
 \E[\psi\psi^\T]\preceq I,\qquad \|\psi(X)\|\le R,\qquad R\ge1.
\]
The labeled row gives access to $e$, with $\E e^2=1$ and $|e|\le B$, $B\ge1$. Estimate
\[
 Q=\|z\|^2,\qquad z=\E[e\psi(X)].
\]
By duality $\|z\|\le1$. Unless specified otherwise norms are Euclidean. A first estimate $b$ gives the identity
\[
 Q=2b^\T z-\|b\|^2+\|b-z\|^2 .
\]
A simultaneous strategy that estimates $z$ then squares it generally needs accuracy of order $\eps$. With an additional linear measurement it suffices to find $b$ to order $\sqrt\eps$, provided the final directional mean can be measured accurately. The distinction is consequential when $R$ is large.

\smallhead{Examples.}
For isotropic regressors without an intercept, standardized response $e$ and $\psi$ equal to the regressor, $Q$ is the population reduction in squared loss relative to the zero predictor. For a two-sample comparison let $X$ be the observation, $e=\pm1$ its fair group label and suppose the pooled marginal is known. Then $4Q$ is squared maximum mean discrepancy for the feature kernel. With the whitened categorical features $\psi_i=\ind_{\{X=i\}}/\sqrt{p_i}$ and positive pooled probabilities $p_i$, $Q$ is the chi-squared divergence of either group law from the pooled law. More generally a positive reweighting $z^\T A z$ with $0\preceq A\preceq I$ uses the features $A^{1/2}\psi$, allowing the weights to reflect known leverage scores in a chosen basis. These examples need the given marginal and normalization. They do not grant free access to both conditional laws.

\section{Refitting and the measurement model}

Let $P$ be a Borel probability law with finite second moments of $(X,Y)\in\R^d\times\R$. For independent draws from $P$ define
\[
 \beta_*\in\arg\min_\beta \E(Y-X^\T\beta)^2,\qquad
 L=\E(Y-X^\T\beta_*)^2>0,\qquad
 R_k=\frac1L\E\min_\beta\frac1k\sum_{i=1}^k(Y_i-X_i^\T\beta)^2 .
\]
Choose the minimum-norm optimizer. Repeated observations count. Fix $B\ge1$ and assume
\begin{equation}\label{e:bounded}
 e=(Y-X^\T\beta_*)/\sqrt L,\qquad |e|\le B\quad\text{almost surely}.
\end{equation}
This is a scale-invariant restriction. In particular, $B=1$ forces $|e|=1$. A bound on $|Y|$ alone does not imply \eqref{e:bounded} with fixed $B$.

The analyst receives $k$, the exact input marginal, $\E XY$ and $\E Y^2$. These determine $\beta_*$ and $L$. A query specifies a Borel function $f$ of one row with values in $[-1,1]$. Its answer can be \emph{any} number within $\tau$ of $\E f(X,Y)$. We call this oracle $\mathrm{STAT}(\tau)$. Functions involving $e$ use its clipping to $[-B,B]$ off the promised support. A batch of queries means that all choices precede their answers. Queries in any round may use the disclosure. For each fixed disclosure, choices and estimates are jointly measurable in the seed and observations. Cost is the maximum number of scalar answers. No cost is assigned to forming the tests or to the disclosure.

Let $q^{\rm det}_1,q^{\rm det}_2,q^{\rm det}_*$ be the smallest worst-case costs for absolute error at most $\varepsilon$ in $R_k$, allowing one round, two rounds and unrestricted interaction. Define $q^{\rm rand}_j$ analogously with probability at least $2/3$ for every law and every allowed answering strategy. Except in the timing comparison of Section~\ref{s:timing}, upper bounds tolerate simultaneous adversarial perturbations of all answers and lower bounds use even fixed response functions of a single query. Constants may depend on $B$.

We use the same query and success conventions for $Q$, querying the row $(X,e)$ and disclosing the feature map and $P_X$. Complexity is worst case over admissible laws and, in the next theorem, over the admissible feature maps. The results do not assert hardness for each fixed map.

\begin{theorem}[Quadratic functionals]\label{t:feature}
Take $r\ge1$, $R\ge1$, $0<\eps\le\eps_0$ and fixed $B$. Put
\[
 m=\min(r,\lceil R^2/\eps\rceil),\quad
 n_0=\min(r,\eps^{-2},(R^2/\eps)^{2/3}),\qquad
 A(\beta)=\frac{\tau^2}{\beta^2}\min(R^2,r/\beta^2).
\]
Write $q_j$ for this problem alone, with $\beta=\eps$ for $j=1$ and $\beta=\sqrt\eps$ otherwise. There is a sufficiently small $c_B>0$ such that the following hold.
\begin{enumerate}
\item At $\tau\le c_B\eps/R$, $q_j^{\rm det}\asymp m$ and $q_j^{\rm rand}\asymp n_0$. With at least two rounds both counts persist up to $c_B\max(\eps/R,\min(\sqrt\eps/R,\eps^2))$.
\item For $\tau\le c_B\max(\eps/R,\eps^2)$,
\[
\begin{aligned}
 \log(1+q_j^{\rm det})&\asymp_B \log(1+m)+A(\beta),\\
 \log(1+q_j^{\rm rand})&\asymp_B \log(1+n_0)+A(\beta).
\end{aligned}
\]
Only the smaller of the squared row radius and $r/\beta^2$ enters the exponent.
\item For $\tau\ge C\max(\eps/R,\eps^2)$ even unlimited interaction fails.
\end{enumerate}
\end{theorem}

The logarithmic estimates leave polynomial factors open outside the exact-rate windows. Dropping the known norm condition on $e$ to $\E e^2\le1$ preserves the upper bounds.

\begin{theorem}[Refitting under absolute error]\label{t:main}
For $d\ge k\ge2$, $0<\eps\le\eps_0$, $B\ge1$, put
\[
 H=\min(d,k),\quad N_H=\min\{\eps^{-2},(H/\eps)^{2/3}\},\qquad
 t_0=\frac{\eps}{\max(B\sqrt k,B^2)},\quad
 t_*=\max(t_0,\eps^2/B^2),
\]
\[
 t_1=\max\{t_0,\min(\sqrt{\eps/k}/B,\eps^2/B^2)\},
 \qquad A_1=B^2 k\tau^2/\eps^2,\qquad A_2=A_* =B^2 k\tau^2/\eps .
\]
For absolute constants $c,C>0$ the costs obey the following bounds.
\begin{enumerate}
\item At $\tau\le c t_0$, for every $j$, $q_j^{\rm det}\asymp H/\eps$ and $q_j^{\rm rand}\asymp N_H$. For $j=2,*$, both exact orders persist through $c t_1$, with no growth restriction on $k$.
\item At $\tau\le c t_*$,
\begin{align}
 \log(1+q_j^{\rm det})&\asymp\log(k/\eps)+A_j,\label{e:d}\\
 \log(1+q_j^{\rm rand})&\asymp\log(1/\eps)+A_j.\label{e:r}
\end{align}
\item At $\tau\ge C t_*$ no number of queries suffices, even with randomization and unrestricted interaction.
\end{enumerate}
All upper bounds remain valid for $d<k$ with the displayed $H$. The lower bounds permit disclosure of the full response marginal. At $B=1$ they use only fair binary responses and input norms at most one. Unit inputs suffice for the count lower bounds at $B=1$.
\end{theorem}

\smallhead{Three regimes.}
For $B=1$, the first change is at $k=\eps^{-2}$ and the second at $k=\eps^{-3}$. For larger $B$ use $k/B^2$ instead. The logarithmic bounds for randomization hold without any restriction on how fast $k$ can grow. The symbols $t_i$ describe scales, leaving a constant-factor window at impossibility. The exponents in \eqref{e:d} must exceed $\log(k/\eps)$ in order to dominate the polynomial cost. Crossing a drawn line by a constant factor does not make a count superpolynomial.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.65cm,y=1.18cm]
\fill[clay!15] (0,0)--(2,1)--(5,1)--(5,0)--cycle;
\fill[pine!13] (0,0)--(5,2.5)--(5,3)--(0,3)--cycle;
\fill[orange!23] (2,1)--(3,1)--(5,2)--(5,2.5)--cycle;
\fill[blue!10] (3,1)--(5,1)--(5,2)--cycle;
\draw[gray!70,dashed] (2,0)--(2,3) (3,0)--(3,3);
\draw[navy,thick] (0,0)--(5,2.5);
\draw[pine,thick] (2,1)--(3,1)--(5,2);
\draw[clay,thick] (0,0)--(2,1)--(5,1);
\draw[->] (0,0)--(5.35,0) node[right] {$a$};
\draw[->] (0,0)--(0,3.3) node[above] {$b$};
\foreach \a in {0,1,2,3,4,5}{\draw (\a,0)--(\a,-.06)node[below]{\small\a};}
\foreach \b in {1,2,3,4}{\draw (0,\b-1)--(-.06,\b-1)node[left]{\small\b};}
\node[font=\footnotesize] at (1,2.76) {I};
\node[font=\footnotesize] at (2.5,2.76) {II};
\node[font=\footnotesize] at (4,2.76) {III};
\node[font=\footnotesize] at (1.65,1.9) {Exact rates};
\node[font=\footnotesize] at (3.4,.49) {Impossible};
\node[font=\scriptsize,rotate=20] at (3.92,1.69) {One exponential};
\node[font=\scriptsize] at (4.47,1.29) {Both exp.};
\end{tikzpicture}
\caption{Fixed $B=1$, $a=\log_{1/\eps}k$, $b=\log_{1/\eps}(1/\tau)$. Axes start at $a=0,b=1$. Read interiors at fixed positive distance from the boundaries in the limit $\eps\downarrow0$. In the orange wedge only one round has exponential cost. In the blue region two rounds reduce its exponent by a factor of order $\eps$.}
\label{fig:phase}
\end{figure}

\begin{corollary}[A single follow-up]\label{c:sep}
At $k=\lceil\eps^{-3}\rceil$, fixed $B$ and $d\ge k$, take $\tau=c_B\eps^2$ with sufficiently small $c_B$. One round needs $\exp(\Omega_B(1/\eps))$ queries even with randomization. Two rounds need $\Theta(\eps^{-4})$ deterministically and $\Theta(\eps^{-2})$ with randomization. Each upper bound uses only one second-round query.
\end{corollary}

The efficient use of randomization requires two steps beyond a direct sketch. Proposition~\ref{p:project} controls a direction selected after seeing adversarially perturbed sketch coordinates. Proposition~\ref{p:log} bounds the fourth moment of a projected sine test and shares groups of these tests across all directions.

In regime I the exact rates and the impossibility threshold are at the same tolerance scale. In regime II the two-round method uses no common pool throughout the guaranteed feasible interval. In regime III the common pool also enters the two-round upper bound. Section~\ref{s:vstat} shows how variance-sensitive answers change the threshold. Theorems~\ref{t:response}--\ref{t:small} give the resulting query costs and dimension dependence.

\subsection{Prior results and distinctions}

Statistical queries originate with Kearns~\cite{kearns}. Kasiviswanathan et al.~\cite{kl} already separate adaptive and nonadaptive statistical queries exponentially using masked parity. Our separation is for one scalar functional of regression data, under disclosure of the entire design law. Feldman, Guzm\'an and Vempala~\cite{fgv} use Kashin representations to estimate the mean of a bounded vector in the statistical query model. We use their Euclidean result explicitly. Li et al.~\cite{li} consider general norms. Variance-sensitive oracles allow different scalar estimation guarantees~\cite{range}.

Foucart~\cite{fou} studies optimal quadratic recovery from prescribed linear observations on ellipsoids, including deterministic observational errors. Juditsky and Nemirovski~\cite{jn} develop estimators for quadratic forms under indirect noisy observations. Meisami~\cite{mei} studies support-function valuation in linear bandits, including adaptive gains on a Euclidean ball under Gaussian noise. Independent noise permits repeated observations to reduce uncertainty. Here the oracle can return the same biased answer indefinitely. Earlier work on learnability~\cite{kong} estimates a population target from individual samples. We target an expectation of fresh empirical optima from bounded population averages.

The companion manuscript~\cite{exact} gives the positive interaction kernel, the triangle family and an exact linear-measurement lower bound on a cube. We prove the reductions in the main text and the cube bound in Appendix~\ref{a:cube}. The questions are how to obtain bounded probes without losing the exact query rate, how to simulate many directions with a common collection of tests, and which tolerance destroys identifiability. Random Fourier features~\cite{rr} and Gaussian importance weights are established tools. Our use of the input law is to certify which combinations of bounded tests approximate the intended directional averages before observing the responses.

Joshi, Misiakiewicz and Srebro~\cite{leap} distinguish leap and cover complexities for sparse support recovery. Our mechanism concerns a scalar, with no support search. A first batch need only find a direction to order $\sqrt\varepsilon$ because polarization makes the remaining error quadratic. The admissible answers are deterministic intervals, including under the variance-sensitive convention of \cite{vstat}. The upper feasibility argument uses the scale grouping familiar from \cite{range}. Moduli and contamination neighborhoods have a long history in robust decision theory, including \cite{robust}. We make no general priority claim for these ingredients.

\section{The interaction between sample positions}\label{s:factor}

The finite reduction and the rank bound are due to the companion~\cite{exact}. We give a version for Borel design laws, without assuming that a pointwise diagonal computes a trace. Write $\mu=P_X$ and let $H_k$ be the projector onto the column space of the $k$-row design. Define
\[
 a(x)=\E[(H_k)_{11}\mid X_1=x],\qquad
 K(x,z)=(k-1)\E[(H_k)_{12}\mid X_1=x,X_2=z].
\]
Integrate over fresh independent remaining rows to fix the versions everywhere. Write $K$ also for the integral operator on $L^2(\mu)$.

\begin{lemma}[Feature reduction]\label{l:factor}
The operator is positive trace class with $K\preceq I$ and $\tr K\le\min(d,(k-1)/2)$. There is a measurable $\ell_2$ feature $\phi$ with $\|\phi(x)\|\le\sqrt{k}$ and second moment a contraction such that
\begin{equation}\label{e:factor}
 R_k=1-\E[a(X)e^2]-\|y\|^2,\qquad y=\E[e\phi(X)].
\end{equation}
The squared length of $y$ after removing its first $m$ spectral coordinates is at most $\min(1,H/(m+1))$.
\end{lemma}
\begin{proof}
Subtract the population fit. The optimized fraction on a batch is $(\|\mathbf e\|^2-\mathbf e^\T H_k\mathbf e)/k$. The off-position gain equals $\langle v,Kv\rangle$ for $v(x)=\E[e\mid X=x]$, with $\|v\|_{L^2}\le1$. This uses conditional independence, even at coincident inputs. Arbitrary deterministic row labels in $L^2(\mu)$ and the projector inequality give $K+\operatorname{diag}(a)\preceq I$, where the diagonal denotes multiplication.

For positivity fix the last $k-2$ rows, put $G=(\lambda I+\sum_{i=3}^k X_iX_i^\T)^{-1}$ for $\lambda>0$ and take a ridge hat matrix. For $s=x^\T Gx$, $t=z^\T Gz$, $b=x^\T Gz$, its first off-diagonal entry is
\[
 \frac{b}{(1+s)(1+t)-b^2}
 =\sum_{j\ge0}\frac{b^{2j+1}}{(1+s)^{j+1}(1+t)^{j+1}}.
\]
Every term is a Gram kernel, the series converges by $b^2\le st$ and the diagonal is $s/(1+2s)\le1/2$. As $\lambda$ decreases to zero, singular value decomposition gives pointwise convergence to $H_k$. All entries are bounded. Averaging gives a positive definite kernel with diagonal at most $(k-1)/2$. Also $s/(1+2s)\le s/(1+s)$, the ridge leverage with only one copy of the specified row. Integrate this inequality and take the limit. Exchangeability gives
\[
 \int K(x,x)\,d\mu(x)\le (k-1)\E(H_{k-1})_{11}=\E\rank H_{k-1}\le d.
\]

The bounded kernel is Hilbert--Schmidt. Positivity also holds on $L^2(\mu)$ by applying finite Gram positivity to iid sampled points and averaging, dividing by the square of sample size and taking the limit. For each positive eigenvalue $\lambda_i$ choose an orthonormal eigenfunction $g_i$, with version $g_i(x)=\int K(x,z)g_i(z)d\mu(z)/\lambda_i$. For any fixed $x$ the same argument with a point mass at $x$ plus a finite linear combination of eigenfunctions times $\mu$ gives
\[
 0\le K(x,x)+2\sum_i c_i\lambda_i g_i(x)+\sum_i c_i^2\lambda_i.
\]
Indeed sample the signed density as weights on the random points. Bounded diagonal and square integrability make the diagonal correction vanish. Minimize over the finitely many $c_i$ to obtain $\sum_i\lambda_i g_i(x)^2\le K(x,x)$. Integration proves the trace bound by monotone convergence. The feature $(\sqrt{\lambda_i}g_i(x))_i$ has diagonal second moment with entries $\lambda_i\le1$. Spectral expansion now yields \eqref{e:factor} and the tail bound by $\lambda_{m+1}\|v\|_{L^2}^2$, taking eigenvalues in decreasing order and padding zeros.
\end{proof}

The diagonal costs one test $a(X)e^2/B^2$ with error at most $B^2\tau$, free at $B=1$. We only use finite projections $\phi_m$, always stopping at available rank. Even at $d=2$, let $X$ equal the second standard basis vector with probability $1/k$ and the first otherwise. Conditional on two copies of the rare vector, with constant probability no further copy occurs and the cross entry is $1/2$. Otherwise it is positive. Thus $\|\phi(X)\|$ can have order $\sqrt k$ on the rare atom. The rank bound does not reduce the worst row norm to $\sqrt d$.

\section{Retaining the exact rates at high precision}\label{s:high}

On a discrete law with atom probabilities $p_x$, reading $\sqrt{p_x}\E[e\mid X=x]$ exactly can involve a multiplier $1/\sqrt{p_x}$. Simply scaling every such query to fit in $[-1,1]$ could amplify errors arbitrarily. We work instead with the vector in Lemma~\ref{l:factor}.

\begin{lemma}[Euclidean mean under bounded queries, after \cite{fgv}]\label{l:kashin}
If $Z$ is any known vector function of one row taking values in the radius-$R$ Euclidean ball in $\R^r$, then $O(r)$ simultaneous queries give an estimate of $\E Z$ with Euclidean error at most $C R\tau$.
\end{lemma}
\begin{proof}
We include the representation argument~\cite{kashin,fgv}. Take $m=C_0r$ and a matrix $A$ with $m$ rows and $r$ columns. One can fix $A$ with
\[
 \|A\|_{\op}\le C_1\sqrt m,\qquad
 \inf_{\|u\|=1}\|Au\|_1\ge c_1m .
\]
Indeed, for independent standard Gaussian entries and fixed unit $u$, the squared Euclidean norm has the $\chi^2_m$ law and exceeds $4m$ with probability exponentially small in $m$ by its moment generating function. A constant fraction of the entries have magnitude at least $1/2$ except with exponentially small probability by the binomial bound. Apply both estimates on a fixed small $\delta$-net of size at most $(1+2/\delta)^r$ and take $C_0$ large. Extension from the net first gives the operator norm bound by division by $1-\delta$. Then the change in $\|Au\|_1$ is at most $\sqrt m\|A\|_{\op}\delta$, giving the second bound for sufficiently small fixed $\delta$.

The image of $[-1,1]^m$ under $A^\T/(c_1m)$ contains the unit ball by its support function. Represent each $Z/R$ by such a coefficient vector, choosing for example the minimum-norm feasible one. This choice is measurable by the finite active-set description of the quadratic program. For each face of the cube the minimum-norm solution of the affine equalities is linear in the right side plus a constant. Check feasibility and select the shortest candidate, a finite Borel comparison. This reasoning is independent of the support size. Query each coefficient. Reconstruction by $RA^\T/(c_1m)$ maps any error vector of norm at most $\sqrt m\,\tau$ to error at most $(C_1/c_1)R\tau$. The zero-radius case needs no queries.
\end{proof}

\subsection{Keeping a random projection bounded}

A random sketch should preserve the squared norm of the mean vector. A sketch that is short enough for this purpose may inflate individual \emph{rows} somewhere in a large support. The next estimate avoids a union bound over the support.

\begin{lemma}[Clipping after projection]\label{l:clip}
Suppose $\psi(X)\in\R^r$ has norm at most $\sqrt k$ and $\E[\psi\psi^\T]\preceq I$. Let $G\in\R^{s\times r}$ have independent $N(0,1/s)$ entries. Let $P$ be Euclidean projection onto the ball of radius $2\sqrt k$ in $\R^s$. Then
\[
 \E_G\left\|\E_{X,Y}\big[e\{G\psi(X)-P(G\psi(X))\}\big]\right\|^2
 \le C\exp(-c s).
\]
\end{lemma}
\begin{proof}
Set $D=I-P$ and $F(G)=\E[e D(G\psi)]$. It has Gaussian mean zero by oddness. For completeness a Gaussian Poincar\'e inequality with a universal constant follows by taking independent copies $G,G'$ and integrating the derivative on the path $G_t=G\cos t+G'\sin t$, $0\le t\le\pi/2$. The velocity is independent of $G_t$ and has the same entry variances. By Cauchy--Schwarz,
\[
 2\E\|F(G)\|^2=\E\|F(G')-F(G)\|^2
 \le \frac{\pi^2}{4s}\E\|J_F(G)\|_F^2 ,
\]
where the subscript $F$ on the norm denotes Frobenius norm. This calculation applies to the Lipschitz, almost everywhere differentiable map here. Differentiation inside the mean follows almost everywhere by Fubini and domination by $|e|\|\psi\|$. Zero features contribute identically zero and nonzero features hit the clipping boundary with probability zero at each fixed time.

For each output index $i$ and matrix row $j$ the derivative with respect to that row is the vector $\E[e\,(\partial_j D_i)(G\psi)\psi]$. The linear map $h\mapsto\E[h\psi]$ has norm at most one from $L^2(P)$ to Euclidean space by the second moment assumption. Consequently
\[
 \|J_F(G)\|_F^2
 \le \E[e^2\|J_D(G\psi)\|_F^2]
 \le s\,\E[e^2\ind_{\{\|G\psi\|>2\sqrt k\}}].
\]
The derivative of $D$ vanishes inside the ball and has operator norm at most one outside. At any fixed nonzero feature the clipping probability is bounded by $\Pp(\chi_s^2>4s)\le \exp(-cs)$. Average and use $\E e^2=1$.
\end{proof}

\section{Simulating many directions with bounded sine tests}\label{s:shift}

The high-precision method estimates a mean directly. At lower precision we first approximate an entire family of linear forms from a common pool of bounded tests. The pool is designed using only the input marginal. No bound on the alphabet size enters its query count.

\begin{lemma}[Common pool]\label{l:shift}
For known $\psi(X)\in\R^r$, $r\ge1$, with $\|\psi\|\le\sqrt k$ and $\E\psi\psi^\T\preceq I$, let $z=\E[e\psi]$. Given $0<\beta\le1$ and $0<\tau\le c'_B\beta^2$, a deterministic one-round estimate of $z$ within Euclidean distance $\beta$ uses at most
\[
 C r\,\tau^{-2}\exp(C B^2 k\tau^2/\beta^2)
\]
bounded queries.
\end{lemma}

\begin{proof}
Fix a $1/2$-net $\mathcal U$ of the unit sphere with at most $5^r$ points, by the disjoint-ball volume bound. For each $g\in\R^r$ put
\[
 f_g(x)=\exp\left(\frac{\|\psi(x)\|^2/k-1}{2}\right)
          \sin\left(\frac{g^\T\psi(x)}{\sqrt{k}}\right).
\]
This is bounded by one. The paid test is $e f_g/B$. For $\lambda>0$ and $u\in\mathcal U$ define the likelihood ratio
\[
 w_u(g)=\exp\big(\lambda\sqrt k\,u^\T g-k\lambda^2/2\big).
\]
If $g$ is standard Gaussian then $\E_g w_u=1$, $\E_g w_u^2=\exp(k\lambda^2)$. After shifting the mean by $\lambda\sqrt k\,u$ the Gaussian characteristic function gives
\begin{equation}\label{e:sine}
 h_u(x):=\E_g[w_u(g) f_g(x)]
       =\exp(-1/2)\sin(\lambda u^\T\psi(x)).
\end{equation}
The exponential multiplier in $f_g$ removes dependence of the damping on the row length. Since $|\sin t-t|\le t^2$,
\[
 \left|\E[e h_u]-\exp(-1/2)\lambda u^\T z\right|
 \le B\lambda^2\E (u^\T\psi)^2\le B\lambda^2 .
\]

\smallhead{Choosing groups without knowing any responses.}
Take a group of $M=\lceil 32 \exp(k\lambda^2)/\tau^2\rceil$ independent Gaussians. For any fixed $u$, the empirical average of
\(
 w_u(g)(f_g,1)
\)
in the Hilbert space $L^2(P_X)\oplus\R$ has expectation $(h_u,1)$ and mean squared deviation at most $2\exp(k\lambda^2)/M$. With probability at least $3/4$ both the function error in $L^2(P_X)$ and the weight-average error are strictly below $\tau$. Generate $J=\lceil 3r\rceil$ independent groups. The probability some net point has no good group is at most $5^r 4^{-J}<1$. We can therefore fix all $JM$ Gaussian locations deterministically. The inequalities are strict and continuous, so rational locations also work. One may choose the first successful tuple in a fixed enumeration. Each direction can use a different group, selected entirely by the known $P_X$. No union bound over response laws or dependence on their cardinality is needed.

\smallhead{Decoding.}
Query every location once. For each $u$, take the weighted average from its chosen group and multiply by $B$. The answer perturbations cost at most $2B\tau$, since the nonnegative weights average at most two. The function approximation costs at most $\tau$ by Cauchy--Schwarz and $\E e^2=1$. Multiplying by $\exp(1/2)/\lambda$ now gives an estimate $d_u$ of $u^\T z$ with error at most
\[
 \exp(1/2)\left((2B+1)\tau/\lambda+B\lambda\right).
\]
Take $\lambda=C'B\tau/\beta$ with $C'$ large, then $c'_B=c'/B^2$ with $c'$ small so this is at most $\beta/5$. The closed ball $\|b\|\le1$ intersected with the slabs $|u^\T b-d_u|\le\beta/5$ contains $z$, since $\|z\|\le1$ by contraction. Select its minimum-norm point $\widehat z$. The two points differ by at most $2\beta/5$ on all net directions, hence by at most $4\beta/5$ in norm. The compact feasible-set choice can also be replaced by a rational search with a small slack in both constraints. This proves the bound.
\end{proof}

\section{Upper bounds and the random follow-up}\label{s:alg}

For $Q$, order the feature covariance eigenvalues and retain the first $m'=\min(r,\lceil64R^2/\eps\rceil)$ coordinates. The discarded mean has squared norm at most $\eps/64$ by the trace bound $R^2$ and Cauchy--Schwarz. For refitting set $m'$ to the number of retained coordinates and retain $\lceil64H/\eps\rceil$ coordinates by Lemma~\ref{l:factor}, with $R=\sqrt k$. Below $\psi$ denotes the retained vector. The diagonal test when present costs at most $\eps/64$ in all stated upper ranges, by taking the common tolerance constant small enough.

\smallhead{Exact-order deterministic bounds.}
Lemma~\ref{l:kashin} on $e\psi$ gives error $CBR\tau$ with $O(m')$ tests. At $\tau\le c\eps/(BR)$ this suffices to square the estimate. With a second round, $\tau\le c\sqrt\eps/(BR)$ gives a vector $b$ within $\sqrt\eps/4$ of $z$, projected onto the unit ball. Measure
\[
 \frac{e\,\operatorname{clip}_{[-T,T]}(b^\T\psi)}{BT},
 \qquad T=64B/\eps .
\]
After rescaling the error in $b^\T z$ is at most $BT\tau+B/T$ since $\E(b^\T\psi)^2\le1$. Hence the correction $2b^\T z-\|b\|^2$ suffices when also $\tau\le c\eps^2/B^2$. The direct and corrected methods together give both polynomial windows.

\smallhead{Beyond the polynomial window.}
Apply Lemma~\ref{l:shift} with its row norm parameter $k$ replaced by $S^2$, where initially $S=R$. For $Q$ we may first discard rows with $\|\psi\|>S$ for
\[
 S=\min(R,128 B\sqrt r/\beta).
\]
Indeed the mean displacement in any unit direction is at most $B\sqrt{\Pp(\|\psi\|>S)}\le\beta/128$ if there is a truncation. Use the original retained features in the correction. Here $\beta=\eps$ or $\sqrt\eps$ according to the round budget. Request vector accuracy $\beta/32$ from the pool, with actual tolerance or, if larger, a sufficiently small constant times $\beta/(BS)$ whenever that floor is at most the lemma's admissible tolerance. If the actual tolerance is below the floor, Lemma~\ref{l:kashin} alone suffices. Thus the polynomial prefactor for the pool is at most $C_B m' S^2/\beta^2\le C_B m^2\eps^{-4}$ since $S^2\le C_B m/\beta^2$. The exponent is $O_B(A(\beta))$. For one round square the estimate. Otherwise apply the same clipped correction. For refitting no row truncation is needed. The pool is only invoked if $c t_0<\tau\le c\eps^2/B^2$, so $k>B^2/\eps^2$ and its prefactor is polynomial in $k/\eps$ uniformly in $B$. Lemma~\ref{l:shift} gives the exponent $O(A_j)$.

\smallhead{Randomized high precision.}
Write $h=R^2$ for $Q$, $h=H$ for refitting. Besides measuring all retained coordinates, consider keeping the leading $m_0$ by Lemma~\ref{l:kashin} and projecting the remaining retained vector $\xi$ by a fresh Gaussian $G$ as in Lemma~\ref{l:clip}. Set $T_0=\|\E[e\xi]\|^2\le\min(1,h/(m_0+1))$. The squared length of the projected mean has expectation $T_0$ and variance $2T_0^2/s$ over $G$. Take either $m_0=0$ and $s=\lceil C\eps^{-2}\rceil$ or $m_0=s=\lceil C(h/\eps)^{2/3}\rceil$. Empty tails need no projection. Chebyshev gives discrepancy below $\eps/8$ except with probability at most $1/12$. For sufficiently small $\eps$, Lemma~\ref{l:clip} and Markov give $\|\E[e P(G\xi)]-G\E[e\xi]\|\le\eps/64$ except with probability at most $1/12$, since $s\gtrsim\eps^{-2/3}$. Query the bounded vector $eP(G\xi)$ via Lemma~\ref{l:kashin}. At the high-precision tolerance its reconstruction error and that of the leading vector are each at most $\eps/64$. The projected mean has norm at most two on the good event. Squaring and adding these estimates proves the stated cost, using the cheapest of the three prescriptions.

\begin{proposition}[A correction after random projection]\label{p:project}
For a retained feature vector and an upper bound $\sqrt\eps\le W\le1$ on the length of its mean $z$, suppose
\[
 \tau\le c\min(\sqrt\eps/(BR),\eps^2/B^2).
\]
Two rounds estimate $\|z\|^2$ within $\eps/2$ with $O(W^4\eps^{-2}+\eps^{-2/3})$ randomized queries. The constants are absolute and the second round consists of just one query.
\end{proposition}

The difficulty is that the covariance of projected features may have arbitrarily large operator norm. A uniform tail bound on their absolute first moments can introduce a dependence on $R$. Instead, we round the direction before the follow-up and control the \emph{signed} clipping bias for a fixed grid of directions. We use the absolute bias estimate only for large residuals.

\begin{proof}
Put $s=\lceil C(W^4\eps^{-2}+\eps^{-2/3})\rceil$, $v=P(G\psi)$ with radius $2R$, $m_G=\E[e v]$ and $z_G=Gz$, where $z$ now refers to the retained mean. As above, with probability at least $5/6$,
$\big|\|z_G\|^2-\|z\|^2\big|\le\eps/8$ and $\|m_G-z_G\|\le\eps/64$.
Use $O(s)$ tests via Lemma~\ref{l:kashin} to estimate $m_G$ to within $\sqrt\eps/32$. Round to a grid with coordinate spacing $\sqrt{\eps/s}/32$ and call the result $b$. On the good event $\|b\|\le2W$ and $\|b-m_G\|\le\sqrt\eps/16$. We may set $b=0$ if its norm exceeds $2W$. There are at most $\exp(C' s\log(1/\eps))$ possible rounded values regardless of the oracle.

Set $T=C_1\max(B/\eps,R\sqrt\eps)$ for a sufficiently large absolute $C_1$. With $D_T(x)=x-\operatorname{clip}_{[-T,T]}(x)$ the bias to control is $\E[eD_T(b^\T v)]$. Split at $L_0=T\eps^4$.

\smallhead{Large residuals.}
Pointwise $|(b-z_G)^\T v|\le T/4$ on the good event. Radial clipping gives $|z_G^\T v|\le |(Gz)^\T G\psi|$. Let $D=(Gz)^\T G\psi-z^\T\psi$. For each fixed row,
\[
 \Pp_G(|D|>u)\le4\exp[-c_2s\min(u^2/(WR)^2,u/(WR))],\quad
 \E_G D^2\le 2R^2/s .
\]
Indeed polarize the squared projected lengths of $z/W\pm\psi/R$, both of norm at most two, and use the chi-squared moment generating function. The variance follows by expanding the Gaussian fourth moment. Since $\E |e|\ind_{\{|e|>L_0\}}\le1/L_0$, Cauchy--Schwarz in $G$ gives
\[
 \E_{G,X,e}|e|\ind_{\{|e|>L_0\}} (|D|-T/4)_+
 \le C_2(R/L_0)\exp(-c_3s\eps/W^2).
\]
Here $R/L_0\le\eps^{-9/2}$ and $s\eps/W^2\gtrsim\eps^{-1/3}$ by the geometric mean of the two terms defining $s$. By Markov the corresponding row average is at most $\eps/128$ except with probability at most $1/24$ for small enough $\eps$. Also $\E|e|(|z^\T\psi|-T/2)_+\le2B/T$. Splitting $T$ into $T/4+T/4+T/2$ proves an absolute bound on the large-residual contribution of $\eps/128+2B/T$.

\smallhead{Small residuals.}
Write $e_0=e\ind_{\{|e|\le L_0\}}$. For each \emph{fixed} grid point $b$ put
\[
 F_b(G)=\E[e_0 D_T(b^\T v)],\qquad
 H_b(G)=\E[e_0^2 h(|b^\T G\psi|/T)],
\]
where $h$ increases linearly from zero at $1/2$ to one at $1$ and is constant on either side. Then $\E_G H_b\le 2\exp(-c_4s\eps/W^2)$ by the scalar normal tail bound. The Lipschitz constant of $H_b$ in Frobenius norm is at most $4L_0/T$. Indeed for any matrix $A$,
\[
 \E[e_0^2\|A\psi\|]\le(\E e_0^4)^{1/2}
                  (\E\|A\psi\|^2)^{1/2}\le L_0\|A\|_F .
\]
Thus $\Pp_G(H_b>\eps^3)\le2\exp(-c_5s/\eps^2)$ by Gaussian concentration.

To recall this last bound, any $L$-Lipschitz scalar $f(G)$ has tails $2\exp(-c s u^2/L^2)$ about its mean. Along the rotation in Lemma~\ref{l:clip}, Jensen bounds the moment generating function of $f(G)-\E f(G)$ by that of the independent-copy difference. A second Jensen bound on the average derivative along the arc bounds the latter at parameter $t$ by $\exp(\pi^2 t^2L^2/(8s))$, since conditional on position the derivative is Gaussian with variance at most $L^2/s$. Smooth approximation by convolution and dominated convergence give the Lipschitz case.

On the symmetric set $\{H_b\le\eps^3\}$, $F_b$ is $C_3\eps^{3/2}$-Lipschitz. For two points $G,G'$ in that set, the difference in $D_T$ vanishes outside the union of their two clipping events. The union has $e_0^2$-weighted probability at most $2\eps^3$, by radial clipping. On this union the difference is at most $2\|(G-G')\psi\|$. Cauchy--Schwarz and contraction give the claim. Extend $F_b$ to the full space with this Lipschitz constant by the infimum of its values on the set plus the constant times distance to the corresponding point. Antisymmetrizing the extension preserves both its values on the set and the Lipschitz bound. The new function has Gaussian mean zero. Applying concentration once more gives
\[
 \Pp_G(|F_b|>\eps/128)
 \le 2e^{-c_5s/\eps^2}+2e^{-c_6s/\eps}.
\]
A union bound over the grid costs probability at most $1/24$ for small $\eps$. This controls every legal choice of the first answers, including choices depending on $G$.

\smallhead{Correction.}
Query $e\,\operatorname{clip}_{[-T,T]}(b^\T v)/(BT)$. Its scaled tolerance is $BT\tau\le C_1 c\eps$. The resulting estimate of $2b^\T m_G-\|b\|^2$ differs from $\|m_G\|^2$ by at most twice the total directional error plus $\|b-m_G\|^2$. With $C_1$ large then $c$ small this and the projection and clipping errors sum to less than $\eps/2$. The total failure probability is at most $1/4$.
\end{proof}

Apply the proposition with $W=1$ or take $m_0=\lceil C(h/\eps)^{2/3}\rceil$ leading coordinates and apply it to the tail with $W^2=\max(\eps,\min(1,h/(m_0+1)))$. Then $W^4\eps^{-2}+\eps^{-2/3}=O(m_0)$. Use the deterministic correction on the leading coordinates, giving error below $\eps/4$ with the constants above. To use one final test, rescale both directional tests by the larger of the two denominators and average them. Multiplication by twice that denominator recovers the sum and the resulting tolerance error is controlled by taking $c$ smaller. The tail truncation and diagonal errors fit in the remaining budget. Taking the best of these constructions and the deterministic algorithm proves the randomized extensions through the two-round polynomial windows in both theorems.

\subsection{Getting the logarithm right at arbitrary dimension}\label{s:logs}

For large $R$ and little interaction, the polynomial prefactor in Lemma~\ref{l:shift} hides an important issue. Even if only $s$ projected coordinates matter, the precision needed to synthesize one of their linear forms might appear to depend polynomially on $R$. We first remove unnecessary dependence on $\eps$ at small rank. Then we bound the variance of an entire random pool after projection. All estimates below are for the original retained features unless a row truncation is stated.

\smallhead{Small rank.}
Suppose we must estimate the mean vector to accuracy $\beta/32$ with $\tau\le c\beta^2/B^2$. Retain only rows of length at most $S$ as above. Let $r'$ be the retained dimension, and split the remaining rows at length $L=c_0\beta/(B\tau)$. Measure the lower part by Lemma~\ref{l:kashin}, at cost $O(r')$ and error at most $\beta/128$ for sufficiently small $c_0$. The upper part has known probability $p\le r'/L^2$ by contraction. If $p>0$, use the pool of Lemma~\ref{l:shift} with radius $S$ and $\lambda=C_0 B\tau/\beta$. Only the approximation in the group selection changes. Require error at most $\min(1,\tau/p)$ in $L^2$ of the \emph{conditional} public law and in the average of the weights. A group size of
\[
 \left\lceil 32(1+p^2/\tau^2)\exp(S^2\lambda^2)\right\rceil
\]
suffices by precisely the second-moment argument there. The actual tests include the upper-part indicator. The function error therefore costs at most $Bp\min(1,\tau/p)\le B\tau$ before rescaling. The sine bias is still bounded using the unconditional contraction. Taking $C_0$ large and then $c$ small makes the vector error from this part at most $\beta/128$. Also $p/\tau\le C r' B^2\tau/\beta^2\le C r'$. Thus the total cost is
\[
 O\big((1+r')^3\exp(C B^2 S^2\tau^2/\beta^2)\big).
\]
The zero-tolerance case uses the direct algorithm. This yields the deterministic logarithms, also for refitting with $S=R$. For the randomized theorem on $Q$, when $r\le\eps^{-2}$ this suffices as well. Indeed $m\le(1+n_0)^2$ there.

\begin{proposition}[Dimension-independent randomized logarithms]\label{p:log}
For the retained feature problem, let $\beta=\eps$ or $\sqrt\eps$ for one or two rounds, respectively. For $0<\tau\le c\eps^2/B^2$ put $A=B^2R^2\tau^2/\beta^2$. The squared length can be estimated within $3\eps/4$ with success probability at least $2/3$ using
\[
 \eps^{-C}\exp(CA)
\]
randomized queries, with at most one in the second round. All constants are absolute.

In the two-round case the target may instead be the squared mean length of a second contraction feature in the same space of radius at most $R/\sqrt\eps$, provided its mean differs from the first by at most $\sqrt\eps/64$.
\end{proposition}

\begin{proof}
As in Proposition~\ref{p:project} let $v=P(G\psi)$ with radius $2R$ and use $s=\lceil C_1(1+A)\eps^{-12}\rceil$ rows. This deliberately large polynomial will only enter the logarithm. Write $v'$ for the second feature projected using the same $G$ and clipped radially at twice its own radius, taking $v'=v$ if unchanged. Put $m_G=\E[e v]$ and $m'_G=\E[e v']$. With probability at least $1-1/24$ both projected squared mean lengths are within $\eps/8$ of their respective unprojected targets and $\|m'_G-m_G\|\le\sqrt\eps/16$. Indeed apply the chi-squared estimate also to the difference of the unprojected means, and apply Lemma~\ref{l:clip} twice to bound each clipping displacement by $\eps/128$. We will recover $m_G$ to within $\beta/64$.

\smallhead{Two nonlinearities.}
Use a fixed $1/2$-net of unit directions in $\R^s$ for the first round. For the possible correction use a fixed $\sqrt\eps/128$-net of the ball of radius two. By volume packing the combined size is bounded by $\exp(C_2s\log(1/\eps))$ independently of $s$ in the logarithmic factor. Define
\[
 T_s=\beta/(C_3 B\tau),\qquad
 T_c=\eps/(C_3 B\tau).
\]
For $u$ in the relevant net, let $x=u^\T v$ for sine and $x=u^\T v'$ for clipping. We claim simultaneously that
\begin{align}
 \big|\E e(x-T_s\sin(x/T_s))\big|&\le\beta/1024,\label{e:bs}\\
 \big|\E e(x-\operatorname{clip}_{[-T_c,T_c]}(x))\big|&\le\eps/1024.\label{e:bc}
\end{align}
The second bound is only needed for the two-round estimate. Take $C_3$ large, then $c$ in the tolerance condition sufficiently small. Using $R'$ for the relevant radius, each threshold $T$ satisfies $(R')^2/T^2\le C_3^2 A/\eps^2$ and $B/T$ is an arbitrarily small constant times the corresponding accuracy $\beta$ or $\eps$.

Here are the details, with failure probability at most $1/24$ in total. For each threshold split at $L_0=T\eps^4$ as before. On $|e|>L_0$ the unnormalized feature second moment $\Sigma$ is a contraction with trace at most $(R')^2/L_0^2\le C_3^2 A\eps^{-10}$. Hence $\|G\Sigma G^\T\|_{\op}\le C_4$ except with probability exponentially small in $s$. Indeed at any fixed unit vector the quadratic form is distributed as $\sum_i\lambda_i g_i^2/s$, for eigenvalues of $\Sigma$ and independent standard normals. Its exponential moment at $s/4$ is at most $\exp(\tr(\Sigma)/2)$. Use a $1/4$-net of size $9^s$ and the bound of twice the maximum on this net. Radial clipping only decreases the quadratic forms. For either residual function $D_T(x)$ in \eqref{e:bs}--\eqref{e:bc}, $|D_T(x)|\le 2x^2/T$. Thus the large-residual contribution is bounded by $8 C_4 B/T$.

For this paragraph let $\psi$ and $v$ denote the relevant unprojected and projected features in each bound. For the other part let $e_0=e\ind_{\{|e|\le L_0\}}$ and put
\[
 H_u(G)=\E[e_0^2\min(1,|u^\T G\psi|/T)^2].
\]
Its mean over $G$ is at most $4(R')^2/(sT^2)\le\eps^3/2$ for small $\eps$. Its Lipschitz constant is at most $4L_0/T$, exactly as in Proposition~\ref{p:project}. On $\{H_u\le\eps^3\}$, the function $\E[e_0D_T(u^\T v)]$ is odd and $C_5\eps^{3/2}$-Lipschitz. To see this use
\[
 |D_T(x)-D_T(y)|\le
 2|x-y|\big(\min(1,|x|/T)+\min(1,|y|/T)\big)
\]
from the derivatives, followed by radial contraction and Cauchy--Schwarz as before. The same extension and concentration argument shows that its absolute value exceeds $\eps/2048$ with probability at most $4\exp(-c_4s/\eps)$ for each fixed $u$. A union bound proves the claim.

\smallhead{The variance of a projected sine test.}
For a fresh independent standard Gaussian $g\in\R^s$ put
\[
 f_g(v)=\exp((\|v\|^2/(4R^2)-1)/2)\sin(g^\T v/(2R)),\qquad
 F_g(G)=\E[e f_g(v)].
\]
For fixed $g$, $F_g$ is odd in $G$ and has Lipschitz constant at most $(1+\|g\|)/(2R)$. This follows by differentiation on the ball, nonexpansiveness of projection and $\E|e|\|D\psi\|\le\|D\|_F$ for any matrix $D$. Gaussian concentration and integration of its tails give
\[
 \E_G F_g^4\le C_6(1+\|g\|)^4/(s^2 R^4).
\]
Averaging over $g$ and applying Markov in $G$, except with probability $1/24$ we have $\E_g F_g^4\le C_7/R^4$. This single bound serves every shift. In fact for $w_u(g)=\exp(\rho u^\T g-\rho^2/2)$ with $\rho=2R/T_s$ and $\|u\|=1$,
\[
 \E_g w_u^2 F_g^2\le(\E_g w_u^4\E_g F_g^4)^{1/2}
 \le C_8 \exp(3\rho^2)/R^2 .
\]
By the Gaussian shift identity, $\E_g w_u F_g=e^{-1/2}\E[e\sin(u^\T v/T_s)]$.

\smallhead{Median decoding.}
If $A$ is below a sufficiently small constant, measure $m_G$ directly with $O(s)$ tests by Lemma~\ref{l:kashin}. Otherwise $T_s/R\le C_9$. Conditional on good $G$, form $C_{10}s$ independent groups, rounding sizes up, each of size
\[
 \left\lceil C_{11}\beta^{-2}\exp(3\rho^2)\right\rceil .
\]
Each test is $e f_g(v)/B$. For a fixed net direction, with probability at least $9/10$ in a group, both the average weight is at most two and the empirical average of $w_u F_g$ is within $\beta/(2048T_s)$ of its expectation. This follows from the last variance estimate, $\E_g w_u^2=\exp(\rho^2)$ and Chebyshev. A binomial tail and a union bound over the $5^s$ directions give a strict majority of successful groups for every direction, except with probability $1/24$. All perturbations in a successful group cost at most $2B\tau$ before multiplying by $\exp(1/2)T_s$. Thus the median of the rescaled group estimates, using \eqref{e:bs} and sufficiently large $C_3$, has error below $\beta/512$ in the linear form. Net slab intersection gives a vector within $\beta/128$ of $m_G$. In the two-round case round it to the nearest correction net point, staying within $\sqrt\eps/64$.

For one round square the estimate. For two rounds use the clipped correction on $v'$ at $T_c$, with bias \eqref{e:bc} and scaled answer error $BT_c\tau=\eps/C_3$. The rounded vector is within $\sqrt\eps/8$ of $m'_G$, so polarization gives the desired accuracy. The exceptional probabilities sum to less than $1/3$. Since $\rho^2=4C_3^2 A$, the query count has the asserted form.
\end{proof}

For refitting this yields the randomized logarithmic upper bound outside high precision. For $Q$ with $r>\eps^{-2}$ replace $R$ in Proposition~\ref{p:log} by $S=\min(R,128 B\sqrt r/\beta)$ and zero all longer rows as before. For the target in two rounds use instead the cutoff $S'=\min(R,128 B\sqrt r/\eps)\le S/\sqrt\eps$. The two mean vectors differ by at most $\sqrt\eps/64$ by the truncation estimate. In either case the final target's squared norm changes by at most $\eps/64$. The exponent is $O_B(A(\beta))$ and $\log(1+n_0)\gtrsim\log(1/\eps)$, completing both randomized upper bounds.

\section{What a bounded measurement can distinguish}\label{s:lower}

We give the reduction from \cite{exact} explicitly, since the size of each coefficient is crucial to the tolerance calculation.

\begin{lemma}[Triangle signals]\label{l:tri}
For any positive integer $n$, there is a family indexed by $\theta\in[-1,1]^n$ on unit inputs in $\R^k$ with fair binary responses, $L=1$, and all disclosed quantities fixed. For constants depending only on the construction,
\[
 R_k=A-\gamma\|\theta\|^2/n,\qquad
 \gamma\ge c_0\min(1,k/n).
\]
For each bounded test its mean has form $a_0+\sum_i a_i\theta_i$ with $|a_i|\le1/n$.
\end{lemma}
\begin{proof}
Put $b=\lceil k/n\rceil$. Take $2nb$ orthogonal planes indexed by $(i,j,\eta)$ with $i\in[n]$, $j\in[b]$ and $\eta\in\{-1,1\}$. Select a plane uniformly and take a uniform vertex of its centered unit equilateral triangle. Given the plane, choose $Y\in\{-1,1\}$ with mean $\eta\theta_i$ independently of the vertex. Thus $\E XY=0$ and $Y$ is fair marginally. Conditional atom probabilities are affine in $\theta$. Given index $i$ the slope in a bounded test is at most one in absolute value, proving the coefficient bound.

Rows from distinct planes have zero interaction. Within a plane of probability $w=1/(2nb)$, the mean interaction between the first two entries conditional on this plane is $u\ge (1-w)^{k-2}/6\ge1/12$. Indeed, when there is no other row there, independent vertices give zero and coincident vertices give $1/2$, with coincidence probability $1/3$. For every other background the mean over two vertices is nonnegative by the fixed-background positivity proof of Lemma~\ref{l:factor}. Hence $\gamma=(k-1)w u\ge\min(1,k/n)/96$, and the diagonal term is fixed.

To reduce the ambient dimension, send each plane isometrically to an independently oriented two-frame in $\R^k$. For each fixed batch the ranks contributed by distinct planes sum to at most $k$. Their randomly oriented image spans therefore form a direct sum almost surely. A random subspace of dimension $r$ meets a fixed subspace of dimension at most $k-r$ trivially almost surely, by constructing it from independent Gaussian columns. The new design is obtained by right multiplication, so equality of ranks preserves its entire column space and its projector. There are finitely many batches. Fix frames that preserve them all and keep all vertices distinct. This leaves unit norms and zero triangle sums unchanged.
\end{proof}

\smallhead{Exact-answer baseline.}
A deterministic procedure on the zero parameter follows its identical transcript for every member of the cube in the common nullspace of the queried linear parts. A vertex of this section has at least $n-q$ saturated coordinates after $q$ queries, since otherwise a nonzero two-sided perturbation would remain in the section. At $q\le n/2$ the targets differ by at least $\gamma/2$. Choosing $n=\lfloor c k/\varepsilon\rfloor$ with a sufficiently small absolute $c$ gives the deterministic lower bound.

For the randomized baseline we use Lemma~\ref{lem:cube}, proved in the appendix following \cite{exact}. It states that for sufficiently large $n$, at most $n/8$ adaptive exact linear measurements of a vector in $[-1,1]^n$ leave some input with probability at least $b_0>0$ of error at least $b_1/\sqrt n$ for $\|\theta\|^2/n$, where $b_0,b_1$ are absolute. Each exact test in Lemma~\ref{l:tri} can be simulated by one such measurement. Take
\[
 n=\left\lfloor c\min\{\varepsilon^{-2},(k/\varepsilon)^{2/3}\}\right\rfloor.
\]
For small $c$, $\gamma b_1/\sqrt n>2\varepsilon$. A fixed number of independent repetitions and a median reduce failure from $1/3$ below $b_0$ on every input. Thus the original budget must be $\Omega(n)$. Exact answers are always admissible at positive tolerance. These arguments prove the exact-answer lower bounds at every tolerance.

\begin{proposition}[Two different exponents]\label{p:lower}
For $0<\varepsilon\le\varepsilon_0$ and every $\tau\ge0$, including for randomized procedures with finite cost,
\[
 q_1^{\rm rand}\ge\tfrac16\exp(c k\tau^2/\varepsilon^2),
 \qquad q_*^{\rm rand}\ge\tfrac16\exp(c k\tau^2/\varepsilon).
\]
\end{proposition}
\begin{proof}
Set $n=k$ in Lemma~\ref{l:tri} and let $\sigma$ be a vector of independent fair signs. For one round compare $\theta=\sigma$ to $\theta'=(1-t)\sigma$ where $t=C_0\varepsilon$ with $C_0$ sufficiently large and $\varepsilon$ small enough that $t\le1$. The target gap $\gamma(2t-t^2)$ exceeds $2\varepsilon$. For a fixed test, Hoeffding's inequality gives
\[
 \Pp_\sigma\left(\left|t\sum_i a_i\sigma_i\right|>\tau\right)
 \le 2\exp(-k\tau^2/(2t^2))
\]
since $\sum_i a_i^2\le1/k$.

For each fixed pair let the first oracle answer exactly. The second copies that answer when admissible and otherwise answers exactly for the second law. Each oracle is now fixed independently of the algorithm's random seed. Couple both runs with the same seed. When the transcripts agree the two outputs cannot both be accurate. Thus the probability of a transcript difference must be at least $1/3$. Conditional on the seed the one-round tests are independent of $\sigma$, so a union bound and averaging over signs and seeds give the first inequality.

For arbitrary rounds replace the two parameters by zero and $t\sigma$ with $t=C_1\sqrt\varepsilon$. The target gap is $\gamma t^2>2\varepsilon$. The exact zero-law path, including all its adaptive choices, is independent of $\sigma$ given the seed. The first transcript difference must occur somewhere on this path. The same union bound therefore applies with the new $t$. This proves the second inequality.
\end{proof}

The smaller baseline of the two exact rates is at least a constant times $\varepsilon^{-2/3}$. The next scaling argument sharpens the dependence on $B$.

\smallhead{Residual sparsity makes the $B^2$ exponent necessary.}
Assume $k\ge 2B^2$ and take $n=\lfloor k/B^2\rfloor$. Give each of the $2n$ signed planes in Lemma~\ref{l:tri} mass $w=1/(2nB^2)$, with one triangle per plane. On these planes multiply the binary response by $B$. Put the remaining probability at $X=Y=0$. Keep the same dimension reduction on the nonzero rows. Then $L=1$ and
\[
 R_k=A-\gamma\|\theta\|^2/n,\qquad
 \gamma=(k-1)w u\gtrsim1,
\]
where $u$ is the mean interaction in one plane. Indeed $kw\le1$ and $(1-w)^{k-2}$ is bounded below by a positive constant. The factor $B^2$ in the squared responses cancels the total active probability. For any bounded test $|a_i|\le1/(nB^2)$, so $\sum_i a_i^2\le C/(kB^2)$. The same two couplings give $\exp(c A_j)/6$ lower bounds. For $k<2B^2$, $A_j$ is bounded in the asserted feasible range, so the exact baseline suffices. Taking the logarithms of the larger bounds proves the lower halves of \eqref{e:d} and \eqref{e:r}.

\subsection{Lower bounds for general feature maps}

The proof for $Q$ uses no regression. For any $n\le r$ choose a uniform index $i\in[n]$ and a fair independent sign $\eta$, and let
$\psi=\eta\min(R,\sqrt n)\,e_i$ with $e_i$ a coordinate unit vector. Take a binary label of conditional mean $\eta\theta_i$. The covariance condition holds and $Q=\min(1,R^2/n)\|\theta\|^2/n$. The preceding exact arguments give $\Omega(m)$ and $\Omega(n_0)$ by taking $n$ a small constant times the respective scales, rounded down. If this is bounded use two different conditional laws on one coordinate.

For the exponential lower bound put $n=\min(r,\lfloor R^2\rfloor)$ and
$S=\min(R,c_0\sqrt n/\beta)$, where $c_0$ is small and $\eps_0$ is chosen so $S\ge\sqrt n$. Each of $n$ coordinates gets one base atom of mass $1/(2n)$ with feature $\sqrt n\,e_i$ and one rare atom of mass $1/(2S^2)$ with feature $S e_i$. Allow a separate type flag. Fill unused mass by a zero feature and independent fair label. Split each displayed atom into two equiprobable polarities $\eta=\pm1$, multiplying both the feature and the indicated conditional binary mean by $\eta$. Then $\E[\psi\psi^\T]$ on these coordinates is the identity.

For one round, the base mean before polarity is $\sigma_i$ in both laws and the rare mean changes from zero to $t\sigma_i$. For arbitrary rounds take zero base means and the same change on the rare atoms. Set $t=C_0\beta S/\sqrt n\le1$ with $C_0$ large then $c_0$ small. In the first case the squared-length gap is at least $t\sqrt n/(2S)$ and in the second it is $nt^2/(4S^2)$. Each exceeds $2\eps$. The change in a query is $t\sum_i a_i\sigma_i$ with $|a_i|\le1/(2S^2)$. In the first case only the query list must be independent of the signs. In the second case the entire null transcript is independent. Proposition~\ref{p:lower}'s argument gives $\exp(cS^2\tau^2/\beta^2)/6$. Here $S^2\asymp\min(R^2,r/\beta^2)$. Finally take the one-round pair with $n=1$ and a fixed positive sign. The answer gaps are at most $C\eps/S=O(\max(\eps/R,\eps^2))$. Common midpoints block all interaction, proving the threshold in Theorem~\ref{t:feature}.

\section{When no precision trade is possible}\label{s:barrier}

Even access to all bounded means up to tolerance can fail. A very infrequent design scale can interact with an abundant smaller scale. The following pair also cancels its population cross moment, blocking identification through the free data.

\smallhead{A pair at three design scales.} First take $B=1$.
Choose
\[
 m=\max\{8,\min(k,\lfloor c_2\varepsilon^{-2}\rfloor)\},
 \qquad \ell=\lceil k/m\rceil,\qquad
 a=1/(8m),\quad b=1/\sqrt m,\quad p=1-2a .
\]
Here $c_2>0$ will be small. Pick a uniform coordinate axis from $\ell$ axes and an independent fair sign $s$. On that axis let the coordinate of $X$ equal $s$ times a magnitude drawn from the following table, where $\eta\in\{-1,1\}$ indexes the two laws.
\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
Magnitude & Probability & Conditional mean of $Y$\\
\midrule
$a$ & $p$ & $s/2$\\
$b$ & $a$ & $s\eta u$\\
$1$ & $a$ & $s(-p/2-\eta u b)$\\
\bottomrule
\end{tabular}
\end{center}
Use binary labels with these means and $0<u\le1$. Both response marginals are fair, $\E XY=0$ by cancellation, and $L=1$. The maximum difference in expectations of a test in $[-1,1]$ is
\begin{equation}\label{e:tv}
 2au(1+b)=2\,\mathrm{TV}(P_+,P_-).
\end{equation}

For two rows on one axis with signed coordinates $x,z$, their interaction is $xz/(x^2+z^2+S)$, where $S$ is the sum of the other rows' squared coordinates on this axis. Different axes give zero. In the gain, the vector of probabilities times magnitudes times the unsigned-row conditional means is
\[
 (pa/2)(1,0,-1)+\eta uab(0,1,-1).
\]
The diagonal contribution is fixed. Expanding the off-position term and using a probability $1/\ell$ of sharing an axis gives
\begin{align}
 R_k(P_-)-R_k(P_+)
 &=4u\frac{k-1}{\ell}\frac{pa}{2}\,ab\,\E J(S),\label{e:gap}\\
 J(S)&=\frac1{S+a^2+b^2}-\frac1{S+a^2+1}
       -\frac1{S+1+b^2}+\frac1{S+2}.\nonumber
\end{align}
This mixed difference is nonnegative by convexity of the reciprocal. With probability at least $1/4$ there are no other magnitudes $b$ or $1$ on the axis and there are at most $2m$ other small rows there. Indeed the first exception has probability at most $2ak/\ell\le1/4$ by a union bound, and the second at most $1/2$ by Markov. On this event $S\le1/(32m)$ and $J(S)\ge m/2$ for $m\ge8$. For sufficiently small $\varepsilon$, if $k\ge8$ then $m\le k$ and $(k-1)/\ell\ge m/4$. If $2\le k<8$, $m=8$, $\ell=1$ and $(k-1)/\ell\ge m/8$. Hence \eqref{e:gap} is at least $c_3 u/\sqrt m$ with an absolute $c_3>0$.

Take $u=C_2\varepsilon\sqrt m$ with $C_2>2/c_3$, then take $c_2$ and $\varepsilon_0$ small enough that $u\le1$. The target gap exceeds $2\varepsilon$. Meanwhile \eqref{e:tv} is $O(\varepsilon/\sqrt m)=O(t_*)$. Returning the midpoint of the two means on every query is admissible under both laws at tolerance $C t_*$ for a large absolute $C$. The identical observations imply failure on at least one law.

\smallhead{Uniform scaling for $B$.}
In the preceding display $t_*$ was evaluated at $B=1$. When $K=k/B^2\ge2$, make the same construction conditional on an active event of probability $1/B^2$, with responses multiplied by $B$ and $X=Y=0$ otherwise. Use $m=\max(8,\min(\lfloor K\rfloor,\lfloor c_2\eps^{-2}\rfloor))$, $\ell=\lceil K/m\rceil$. The probability of an active visit to a given axis is now $1/(\ell B^2)$. Thus in \eqref{e:gap} replace $(k-1)/\ell$ by $(k-1)/(\ell B^2)$ and use the diluted background. This coefficient is still at least $m/8$ when $K\ge8$, and at least $m/8$ when $2\le K<8$. The same event bounds hold as $K/\ell\le m$. The query gap in \eqref{e:tv} is divided by $B^2$, proving the required threshold up to constants.

For $k<2B^2$ and $B\ge\sqrt2$, choose $X=1$ with probability $1/(2B^2)$ and $X=0$ otherwise. On these two atoms the probabilities of a nonzero response are respectively $\theta$ and $(2-\theta)/(2B^2-1)$. Whenever nonzero it is a fair sign times $B$. Then $L=1$, all public data are fixed and the gain $1-R_k$ is
\[
  (B^2\theta/k)\{1-(1-1/(2B^2))^k\}.
\]
The factor multiplying $\theta$ is at least $1/4$ by the second-order union bound. Taking $\theta=1/2\pm 8\eps$ gives a gap greater than $2\eps$ and total variation $16\eps/B^2$. For bounded $B<\sqrt2$ use the undiluted construction. This proves part 3.

\begin{theorem}[Modulus and contamination]\label{t:tv}
For $d\ge k\ge2$, let $\omega_{k,B}(u)$ be the supremum of $|R_k(P)-R_k(Q)|$ over laws satisfying \eqref{e:bounded} with common disclosure and total variation at most $u$, in the convention $\sup_A|P(A)-Q(A)|$. Uniformly for $0\le u\le1$,
\[
 \omega_{k,B}(u)\asymp
 \min\{1,\ \max(B^2,B\sqrt k)u,\ B\sqrt u\}.
\]
The lower bound still holds for common response marginal. In particular at fixed $B$ this simplifies to the fixed-bound rate $\Theta_B(\min(\sqrt k\,u,\sqrt u))$.
\end{theorem}
\begin{proof}
Let $\Delta$ be the difference in conditional residual means. With a common marginal, disintegration gives $\E_\mu|\Delta|\le 2Bu$ and $|\Delta|\le2B$. Hence the feature displacement is at most $2B\sqrt k\,u$ by the row bound and at most $2B\sqrt u$ by contraction. Squaring costs at most twice the displacement. The diagonal changes by at most $B^2 u$ because its integrand lies in $[0,B^2]$. Combine these estimates with $0\le R_k\le1$, distinguishing $u\le1/B^2$ and larger $u$. For the converse choose $\eps$ a sufficiently small constant times the right side. The pairs above have TV at most $C\max(\eps/\max(B^2,B\sqrt k),\eps^2/B^2)\le u$. The zero endpoint is immediate.
\end{proof}

\smallhead{A population contamination experiment.}
For $0<\eta<1/2$, observe the full law $(1-\eta)P+\eta G$ with arbitrary $G$, as well as the clean public disclosure. A pair with $\mathrm{TV}(P,Q)\le\eta/(1-\eta)$ has overlapping contamination neighborhoods. The measure $(1-\eta)\max(dP,dQ)$, interpreted with respect to $P+Q$, has mass at most one and can be topped up to a probability. Conversely any common observation must dominate both scaled measures. Thus even infinite data leave worst-case absolute error at least $\omega_{k,B}(\eta/(1-\eta))/2$ in the population experiment. The clean laws share the disclosed moments. The contaminated observation need not share them.

\begin{proposition}[Uncontrolled standardization]\label{p:rare}
Without \eqref{e:bounded}, for every $\tau>0$ and fixed $k,d\ge2$ the worst-case expected absolute error is $1/2$, even with both marginals disclosed, $\|X\|\le1$, $|Y|\le1$ and arbitrarily many bounded queries.
\end{proposition}
\begin{proof}
Take distinct coordinate unit vectors $u,v$. Assign mass $\rho$ each to $X=0$ and $X=u$, and all remaining mass to $X=v$. In one law place a fair sign response on the first rare atom and zero elsewhere. In the other place the sign on the second rare atom. The marginals and second moments agree and $L=\rho$. The first fraction is one. In the second law a single row at $u$ is fit exactly. If $N$ rows occur there the optimized mean loss is at most $N\ind_{\{N\ge2\}}/k$. Thus the second fraction is at most $(k-1)\rho$ by the binomial factorial moment. Test means differ by at most $4\rho$, permitting a common midpoint for $\rho\le\tau/2$. Send $\rho$ to zero. The constant estimator $1/2$ supplies the matching upper bound.
\end{proof}

This obstruction is specific to bounded test values. Rescaling the nonzero responses by $1/\sqrt\rho$ preserves the two fractions and gives another example with $L=1$ if no bound on $|Y|$ is imposed.

\section{When the oracle responds to variance}\label{s:vstat}

For a query $0\le f\le1$ of mean $p$, $\mathrm{VSTAT}(M)$ permits any answer at distance at most
\[
 \max(1/M,\sqrt{p(1-p)/M})
\]
from $p$~\cite{vstat}. Here $M\ge1$ is the oracle parameter. It does not count examples from a single reused data set.

\begin{theorem}[Variance-sensitive queries]\label{t:vstat}
For $d\ge1$, $k\ge2$, $0<\eps\le\eps_0$ and $H=\min(d,k)$, the randomized query counts satisfy
\[
 q^{V}_1\ge\tfrac16\exp(c H/(M\eps^2)),\qquad
 q^{V}_*\ge\tfrac16\exp(c H/(M\eps)).
\]
At $d\ge k=\lceil\eps^{-3}\rceil$, fixed $B$ and $M=C_B\eps^{-4}$ with $C_B$ large, the one-round cost is at least $\exp(\Omega_B(1/\eps))$, while the optimal two-round randomized count is $\Theta(\eps^{-2})$.

For feasibility with any finite number of queries, put
\[
 J_0=1+\log\!\left(1+\min\{k/B^2,1/\eps\}\right).
\]
If $M\ge C B^2 J_0/\eps^2$, one deterministic round suffices. If $M\le c B^2 J_0/\eps^2$, even unrestricted interaction and randomization fail. The constants are absolute. The feasibility obstruction already works in dimension one for every $k$ and $B$.
\end{theorem}

\begin{proof}[Query lower bounds and the separation]
For $d\ge k$ use Lemma~\ref{l:tri} with $n=k$. Compare $\theta=\sigma/2$ with $(1-t)\sigma/2$ for one round, and zero with $t\sigma$ for arbitrary rounds. With $t=C_0\eps$ and $t=C_1\sqrt\eps$ respectively, all amplitudes are at most $1/2$ and the target gaps exceed $2\eps$ for small enough $\eps$. If
$g=\eta(f(X,1)-f(X,-1))/2$, the slope on coordinate $i$ is $a_i=\E[g\mid i]/k$. Conditional variance and Jensen give
\[
 p(1-p)\ge\operatorname{Var}(f)\ge\tfrac34\E g^2
 \ge\tfrac34 k \sum_i a_i^2 .
\]
Thus the ratio of the allowed error to the Euclidean length of the query's slope is at least $\sqrt{3k/(4M)}$ whenever the slope is nonzero. The sign coupling of Proposition~\ref{p:lower} now has discrepancy probability at most $2\exp(-3k/(8Mt^2))$ per test. Zero slopes never separate. This proves both lower bounds for $d\ge k$.

\smallhead{A two-scale design in every dimension.}
We use the full-activity case of the sign construction in~\cite[Lemma 5]{labels} and give the argument here. Set $h=\min(d,k)$ and $\beta=1/(100k)$. Choose a uniform axis $j\in\{1,\ldots,h\}$ and an independent fair orientation $\eta$. Independently take $(a,\xi)=(\beta/(1-\beta),1)$ with probability $1-\beta$ and $(1,-1)$ otherwise. For a parameter $\theta\in[-1/2,1/2]^h$, let $S$ be a fresh sign of mean $\theta_j$ independent of the other choices given $j$. Set $X=\eta a\,\mathbf e_j$ and $Y=\eta\xi S$, with $\mathbf e_j$ the coordinate vector. Both marginals are fixed. Since $\E a\xi=0$, the population fit can be zero and $L=1$.

For constants $D_0$ and $\gamma$ independent of $\theta$,
\[
 1-R_k=D_0+\gamma\|\theta\|^2/h,\qquad
 \gamma=\frac{k-1}{h}\E\frac{\xi_1\xi_2 a_1 a_2}{a_1^2+a_2^2+T}\ge\frac18.
\]
Indeed $D_0$ is the diagonal contribution. Distinct positions interact only on the same axis, an event of probability $1/h$. Given this event, $T$ is the energy of the remaining rows on that axis. With probability at least $.99$ every scale in the batch is small. Then the ratio is $1/(2+N)$ for $N$ binomial with parameters $k-2,1/h$. A negative term needs a large scale on one of the first two rows and has magnitude at most $1/2$. Jensen's inequality gives a lower bound $.99/(2+k/h)-\beta\ge h/(4k)$ on the expectation, proving the claim.

For $d<k$ apply the same coupling to this family, writing $H=h$. With $g=\eta\xi(f(X,1)-f(X,-1))/2$ and $a_j=\E[g\mid j]/H$, the test mean is a constant plus $\sum_j a_j\theta_j$. Thus $p(1-p)\ge (3/4)\E g^2\ge(3/4)H\sum_j a_j^2$. The same two comparisons give the stated exponents with $H$. For absolute-error tests in $[-1,1]$ we also have $\sum_j a_j^2\le 1/H$, so Proposition~\ref{p:lower} holds with $H$ in place of $k$ and modified absolute constants. This does not replace $k$ in the upper bounds on tolerance.

For the separation at $d\ge k$, rescaling $f$ into $[0,1]$ simulates $\mathrm{STAT}(2/\sqrt M)$ with one query. Corollary~\ref{c:sep} and the exact-answer lower bound prove the example.
\end{proof}

\subsection{A feasible, potentially very large batch}

Truncate the spectrum as in Section~\ref{s:alg}. For each direction in a $1/2$-net let $h=u^\T\psi$, so $\E h^2\le1$ and $|h|\le\sqrt k$. Estimate $\E[e h]$ to within $\eps/64$ by the following fixed tests. First use the set $|h|\le B$. For each sign of $eh$ query its positive part on this set divided by $B^2$. Each error after rescaling is at most $B/\sqrt M+B^2/M$, since $\E|eh|\le1$. Next split
$B<|h|\le\min(\sqrt k,C_0B/\eps)$ into intervals $a<|h|\le2a$ starting at $B$ and doubling, truncating the last. There are $O(J_0)$ such intervals. On each query both signed parts separately, dividing by $2Ba$. For interval probability $p_a$, the two errors sum to at most $4Ba(\sqrt{p_a/M}+1/M)$. Sum by Cauchy--Schwarz using $\sum a^2p_a\le1$ and $\sum a\le 2C_0 B/\eps$. The remaining tail costs at most $\eps/C_0$ by the second moment and the residual bound. Total error is at most
\[
 C_1\{B\sqrt{J_0/M}+C_0 B^2/(\eps M)\}+\eps/C_0.
\]
Take $C_0$ large then increase the constant in $M$. A feasible vector in the unit ball satisfying all net slabs differs from the true vector by at most $\eps/16$. The diagonal query has scaled error at most $B/\sqrt M+B^2/M$. Squaring and including truncation proves feasibility. The size of this net can be exponential in $H/\eps$.

\subsection{Why a single rare scale misses a logarithm}

Take $K=k/B^2\ge2$ and let $J=\max(1,\lfloor\log_4\min(K,1/\eps)\rfloor)$, comparable with $J_0$. With probability $1-1/B^2$ return $X=Y=0$. On the active event draw an independent fair sign $s$ and a positive magnitude $x$ from the table. Set $X=sx/D$ and take $Y=\pm B$ with conditional mean $B s$ times the last column. Put $D=8K$, $p_D=1/D$, $p_j=1/(8J4^j)$ and $p_0=1-p_D-\sum_{j=1}^Jp_j$. Compare $\eta=\pm1$.
\[
\begin{array}{ccc}
 x & \text{active probability} & \text{signed mean coefficient}\\ \hline
 1 &p_0&1/2\\
 2^j,\quad 1\le j\le J&p_j&\eta t\,2^j\\
 D&p_D&-p_0/2-\eta t/8
\end{array}
\]
Choose $t=C_2\eps$ with an absolute constant to be fixed. Since $4^J\le\max(4,1/\eps)$, the coefficients are all at most $3/4$ in absolute value for sufficiently small $\eps$. The cross moment cancels, the response marginal is fixed and $L=1$.

\smallhead{Separation.}
Let $S$ be the sum of the other $k-2$ squared magnitudes before division by $D$, with inactive rows contributing zero. For $1\le j\le J$ set
\[
 F_j(S)=\frac1{S+1+4^j}-\frac1{S+1+D^2}
              -\frac1{S+D^2+4^j}+\frac1{S+2D^2}.
\]
As in \eqref{e:gap}, expansion of the expected fitted gain gives
\[
 R_k(P_-)-R_k(P_+)=4\,\frac{k-1}{B^2}\,\frac{p_0}{2}\,
                  \frac{t}{8J}\sum_{j=1}^J\E F_j(S).
\]
The common scale $D$ cancels in the projector. All mixed differences are nonnegative. The probability of any background magnitude $D$ is at most $1/8$, and the expected background sum omitting those magnitudes is at most $9K/8$. Thus $S\le4K$ with probability at least $1/2$. On that event $4^j\le 2K$, so $F_j(S)\ge1/(7K)-2/(64K^2)\ge1/(10K)$. The gap exceeds $2\eps$ for sufficiently large $C_2$.

\smallhead{Indistinguishability.}
Fix any bounded $[0,1]$ test. Put $m=\min(p,1-p)$ for its mean under either selected law. Let $d_j$ be the mean over signs $s$ of the absolute difference between its two active label values at magnitude $2^j$, and define $d_D$ analogously. Both conditional label probabilities are at least $1/8$, so
$\sum p_j d_j+p_Dd_D\le 8B^2m$, with the sum over $1\le j\le J$. For every $v>0$,
\[
 \sum_j p_j2^j d_j
 \le 8v B^2m+\sum_{2^j>v}p_j2^j
 \le 8v B^2m+C/(Jv).
\]
Optimizing gives $O(B\sqrt{m/J})$. Also $p_D d_D\le\sqrt{8p_D B^2m}\le C B\sqrt{m/J}$. Thus the difference of means is at most $C t\sqrt{m/J}/B$ after including the active probability. When $m=0$ it vanishes. Otherwise $p(1-p)\ge m/2$. For $M\le c B^2J/\eps^2$ a common answer is legal on every test. This proves the obstruction.

For $k<2B^2$ and $B\ge\sqrt2$, use the two-atom construction in Section~\ref{s:barrier}. Its two joint probability tables have chi-squared divergence $O(\eps^2/B^2)$ in either direction. Indeed the nonzero-label cells have baseline mass of order $B^{-2}$ and differences $O(\eps/B^2)$, and the two changed zero-label cells have mass at least a constant times $B^{-2}$. Center the test at its mean under one law and apply Cauchy--Schwarz to its product with the likelihood-ratio difference. The difference of test means is at most $C\eps\sqrt{p(1-p)}/B$. This suffices as $J_0=O(1)$. For $B<\sqrt2$ in this range take $B=1$ in the multiscale construction. This completes Theorem~\ref{t:vstat}.

\subsection{How many variance-sensitive queries suffice?}\label{s:counts}

The logarithm $J_0$ in Theorem~\ref{t:vstat} measures how many \emph{design} scales can impede feasibility. The query count can depend on a different logarithm. Below $\beta=\eps$ for one round and $\beta=\sqrt\eps$ for two rounds or unrestricted interaction. Write $q_D,q_R$ for the deterministic and randomized costs of the selected round model under $\mathrm{VSTAT}(M)$. The proofs are in the accompanying supplement, Sections S1--S5. The assumptions of Theorem~\ref{t:vstat}, including the variance convention, apply throughout.

\begin{theorem}[Response scales]\label{t:response}
Suppose $d\ge k$, $1\le B\le\eps^{-p}$ for a fixed $p>0$ and $M\ge C_p B^2 J_0/\eps^2$.
Set $J_+=1+\log B$. Then
\[
\begin{aligned}
 \log(1+q_D)&\asymp_p \log(k/\eps)+kJ_+/(M\beta^2),\\
 \log(1+q_R)&\asymp_p \log(1/\eps)+kJ_+/(M\beta^2).
\end{aligned}
\]
If also $M\ge C_p k J_+/\beta^2$, then $q_D\lesssim_p (k/\eps)J_+$ and $q_R\lesssim_p N_k J_+$, with $N_k=\min\{\eps^{-2},(k/\eps)^{2/3}\}$. For fixed $B$ these are matching count bounds, by the exact-answer lower bounds. The last round can use several queries.
\end{theorem}

\smallhead{Why another logarithm appears.}
In the triangle construction use the same hidden sign across response magnitudes $2^j$ of mass $1/(2J4^j)$ for $1\le j\le J$. With $J$ of order $1+\log\min(B,1/\eps)$ the magnitudes can carry a common perturbation, while a bounded test sees only a small slope. For $B\ge2$ take $J=\lfloor\log_2\min(B,1/(2t))\rfloor$, $t=C\beta$. If $m_*$ is the smaller of the unbiased reference mean of the test and its complement, its mean shift $t\sum_i c_i\sigma_i$ satisfies
\[
 kJ\sum_i c_i^2\le m_*\,\frac34\frac{2^J-1}{2^J+1}.
\]
Ordering the positive scores by magnitude gives equality for their common indicator. This identity concerns the slope alone. Coupling to the exact baseline and comparing the actual variance factors gives the count lower bound. A single magnitude suffices at $B<2$.

For the upper bound, shift a shared collection of Gaussian linear probes, clipping only at a distant threshold. A public fourth-moment check controls errors even for labels concentrated on unusual rows. Separate dyadic sums account for the signal and the centered Gaussian noise. In the randomized method, conditions involving labels serve only in the proof for the actual law. Medians over groups avoid assuming the analyst can check those conditions. Sections S1--S2 give the error budgets and the vector probes used in the polynomial window. At $B=1$ the design logarithm can increase the required $M$ even though the exponent has no response logarithm. Section S1 also gives bounds for unrestricted $B$.

\begin{theorem}[Dependence on ambient dimension]\label{t:allv}
Keep the preceding growth and feasibility conditions on $B,M$ but allow $d\ge1$. Put
\[
 H=\min(d,k),\quad K_*=\frac{k}{B^2H},\quad
 E_*=\frac{\min(k,B^2H)}{M\beta^2}
 \left[1+\log\min\{\eps^{-1},\max(K_*,K_*^{-1})\}\right].
\]
Then
\[
\begin{aligned}
 \log(1+H)+E_* &\lesssim \log(1+q_D) \lesssim_p \log(H/\eps)+E_*,\\
 \log(1+\min(H,\eps^{-2}))+E_* &\lesssim \log(1+q_R) \lesssim_p \log(1/\eps)+E_* .
\end{aligned}
\]
The lower bounds allow arbitrary $B$. Both comparisons match in order if $H\ge\eps^{-a}$ for any fixed $a>0$, with constants allowed to depend on $a,p$.
\end{theorem}

Section S5 uses a response perturbation on sparsely visited axes for $K_*<2$ and a compensated design perturbation for $K_*\ge2$. In the upper bound the retained feature has both trace at most $H$ and squared radius at most $k$. Its label-weighted trace is at most $\min(k,B^2H)$. Trimming at $C B\sqrt H/\beta$ in round one and $C B\sqrt H/\eps$ for correction keeps those two errors distinct. A shared projection preserves proximity of the means. Polarizing against the more accurate second mean only incurs a squared distance to the first estimate.

\subsection{A rank bound for large batches}\label{s:rank}
For $k$ sufficiently large relative to $d$ and $B$, one can approximate the entire expected fitted gain by a squared mean, absorbing even the diagonal of \eqref{e:factor}. The statement is uniform over labeled laws for the same public design.

\begin{theorem}[A public surrogate]\label{t:rank}
Assume
\begin{equation}\label{e:rank}
 k\ge C B^2d\,\eps^{-1}\log(2d/\eps).
\end{equation}
There is a public Borel feature $\psi(X)\in\R^d$ with $\E\psi\psi^\T\preceq I$ such that
\[
 0\le 1-R_k-\|\E[e\psi]\|^2\le\eps/16.
\]
The exact deterministic and randomized counts are respectively $\Theta(d)$ and $\Theta(\min(d,\eps^{-2}))$ at any allowed number of rounds. The same orders hold for $\mathrm{STAT}(\tau)$ at $\tau\le c\eps^2/(B^2\sqrt d)$. No pointwise feature bound is assumed.
\end{theorem}

\smallhead{Origin of the rank bound.}
Write $D$ for the sample design, $A=D^\T D/k+\lambda I$ and $g=D^\T\mathbf e/k$. Choose a public $\lambda>0$ by bounded convergence so the expected ridge gain differs by at most $\eps/256$ from the unregularized gain, uniformly since $|e|\le B$. With $L_0=C_0B^2d/\eps$ form the regularized scatter matrix
\[
 S=\lambda I+\E\left[\min\{1,L_0/(X^\T S^{-1}X)\}XX^\T\right]
\]
with weight one at zero. Iteration from $\lambda I$ is increasing and bounded. This is a clipped scatter equation related to~\cite{scatter}. Matrix Chernoff~\cite{chernoff} gives $\Pp(\mathcal G^c)\le\eps/512$ for $\mathcal G=\{A\succeq S/2\}$. The loss off $\mathcal G$ is at most $\Pp(\mathcal G^c)+B\sqrt{\Pp(\mathcal G^c)/k}$ by the variance of the sample mean of $e_i^2$.

Let $T=\E[\ind_{\mathcal G}A^{-1}]$ and $b=\E[\ind_{\mathcal G}A^{-1}g]$. Completing the square gives
\[
 \E[\ind_{\mathcal G}g^\T A^{-1}g]-b^\T T^{-1}b
   =\min_v \E[\ind_{\mathcal G}(g-v)^\T A^{-1}(g-v)] .
\]
Use $v=\E[eX\ind_{\{X^\T S^{-1}X\le L_0\}}]$. The clipped rows cost at most $4B^2d/k$ by variance, and the others at most $2B^2d/L_0$ by ridge contraction. Exchangeability identifies $T^{-1/2}b=\E[e\psi]$, with $\psi(x)=T^{-1/2}\E[\ind_{\mathcal G}A^{-1}x\mid X_1=x]$. The same one-sided inequality for arbitrary square-integrable scalar labels proves contraction. Section S3 supplies the details, the truncation needed for bounded probes, and the axis lower bound. If also $k\ge C B^2d/\eps^2$ and $B$ is fixed, Section S3 gives the two absolute-tolerance logarithms at $\tau\le c_B\eps^2$. They are of orders
\[
 \log(1+d)+d\tau^2/\beta^4,\qquad
 \log(1+\min(d,\eps^{-2}))+d\tau^2/\beta^4
\]
respectively. A single axis already gives impossibility at $\tau\ge C_B\eps^2$.

\begin{theorem}[Locating a scale]\label{t:small}
Under \eqref{e:rank}, allow arbitrary $B\ge1$ and set
\[
 J=1+\log(1/\eps),\quad W=\frac{M\eps^2}{B^2J}\ge C,\quad
 F=1+\frac{J}{1+\log W},\quad E_d=\frac{d B^2J}{M\beta^2}.
\]
Then
\[
 \log(1+q_D)\asymp\log(1+d)+E_d+\log F,\qquad
 \log(1+q_R)\asymp\log(1+\min(d,\eps^{-2}))+E_d+\log F .
\]
At $d=1$, $q_D\asymp F$ and
$1+J/(1+\log W+\log J)\lesssim q_R\lesssim F$.
\end{theorem}

The scale cost persists even though a scalar needs only constantly many exact measurements. On a common exact transcript each deterministic test rules out only $O(1+\log W)$ geometric levels. If many survive, perturb all surviving levels. For a randomized procedure the perturbation must be chosen independently of its seed. Choosing one hidden level costs an additional $\log J$ in the lower-bound denominator. The upper bound groups adjacent levels when $W$ is large. Sections S3--S4 prove these statements, including the floor cost of the last, possibly incomplete group. These bounds match in logarithm without specifying which future tests are visible to the oracle.

\subsection{When the oracle sees the audit}\label{s:timing}

Here we record the sharper scalar results of the companion working paper~\cite{timing}. They use the same rank reduction and compensated design as Sections S3--S4. The shared steps are counted once. The timing assumptions below apply only to this comparison.

\smallhead{Who sees the tests.}
Take $d=1$, $B\ge1$, $0<\eps\le\eps_0$, $k\ge C B^2 J/\eps$ and $W\ge C$, with $J,W,F$ from Theorem~\ref{t:small}. Each $\mathrm{VSTAT}(M)$ test has range $[0,1]$ and uses the Bernoulli variance at its mean, even for a fractional test. Let
\[
 F_{\rm audit}=1+\frac{J}{1+\log W+\log J}.
\]
A current-batch oracle knows the law, the transcript and every test in the current batch. It fixes all its replies before seeing the next batch and has no access to future private choices. A fixed map instead chooses an admissible answer for each test before the seed is drawn. For success probability at least $2/3$ against every allowed strategy, the randomized counts in~\cite[Theorem~1]{timing} are
\[
\begin{array}{lcc}
 \text{Oracle} & \text{One batch} & \text{At least two batches allowed}\\
 \hline
 \text{Current batch visible} & \Theta(F) & \Theta(F_{\rm audit})\\
 \text{Fixed map} & \Theta(F_{\rm audit}) & \Theta(F_{\rm audit}) .
\end{array}
\]
The last column includes unrestricted interaction. Deterministic counts are $\Theta(F)$ throughout. At fixed large $W$ this distinguishes order $J$ from order $J/\log J$.

\smallhead{What the second batch buys.}
After reducing to the mean of $e\psi(X)$, estimate its contributions on coarse groups of geometric scales. Let $a_i$ be the error on group $i$, with public bound $R_i$. Finer tests on that group cost more but have aggregate error at most $r_i$. For $R=\sum_i R_i$ and $r=\sum_i r_i$ sample groups independently with probabilities $\pi_i=(R_i/R+r_i/r)/2$ when groups are present. Add the average of the fine estimate minus the coarse estimate divided by $\pi_i$ to the original sum. The fine errors cost at most $2r$ pointwise. The sampled coarse errors divided by $\pi_i$ have magnitude at most $2R$ and mean $\sum_i a_i$ once the first answers are fixed. This last claim requires an independent sample of group indices. A fixed map supplies the independence even in one batch. With a visible list the oracle can concentrate its errors on unchecked groups. The matching one-batch lower bound translates a product prior over response parameters on scales that escape the entire visible list~\cite[Sections~5--6]{timing}.

\smallhead{Partial information.}
For an ordered schedule $S$ of tests and batches chosen before \emph{any} numerical answers, allow at least two batches and let the current-batch oracle receive an adversarial summary of at most $b$ bits in total before answering. For integer $b\ge0$ the randomized count in~\cite[Section~9]{timing} is
\[
 \Theta\left(1+\frac{J}{1+\log W+\log^+(J/(b+1))}\right),
 \qquad \log^+x=\max(0,\log x).
\]
The same order holds for a channel from $S$ with output $Z$ and $I(S;Z)\le b$ bits for each true law. Count all advance side information, including shared coins. For the upper bound the first list is deterministic and the private audit draw $U$ generates $S$. Conditional on the law, $U,S,Z$ form a Markov chain in that order. Independent oracle randomization may be appended to $Z$.

Write $A=J/(b+1)$. If $W\ge A$, use the deterministic strategy. Otherwise group $\ell=\max(1,\lfloor(\log_2 A)/4\rfloor)$ consecutive bins and draw $\lceil C(b+1)4^\ell\rceil$ groups with replacement, as in~\cite{timing}. Since $R\lesssim\eps\,2^\ell$, under the product of the marginals of $U,Z$, the companion's fixed-message Hoeffding estimate makes the probability $p$ of a coarse discrepancy above $\eps/16$ at most $e^{-6(b+1)}$. If $q$ is the probability under their joint law, data processing for the event gives
\[
 q\log(1/p)-\log 2\le D_{\rm KL}(P_{U,Z}\|P_U P_Z)\le b\log 2 .
\]
Thus $q\le(\log 2)/6<1/6$, also when $p=0$ by absolute continuity. The fine error bound holds for every draw. The finite-message lower bound uses a short mask of surviving scales, so it also applies to the information budget. The converse for partial information requires the prearranged schedule. It does not cover schedules selected from earlier numerical answers.

\smallhead{How large must the refitting batch be?}
The same companion~\cite[Section~7]{timing} gives a separate obstruction in dimension $d$. Put $K=k/(dB^2)\ge e^8$. Some finite design and compatible laws with common marginals force error at least
\[
 \frac{\log K-\log\log K-2}{2K}
\]
for every deterministic decoder using at most $d$ adaptive exact one-row expectations. Even a public $d$-vector feature has zero residual-weighted mean on a law whose gain is at least twice this bound. The construction varies two response parameters per axis and uses a vertex of the kernel of the baseline measurements intersected with the parameter cube. For $d=1$ this matches the sample-size order for one feature in Theorem~\ref{t:rank}. It leaves the dimension dependence, larger measurement budgets and randomized decoding separate.

\section{Computation, privacy and one-bit answers}\label{s:compute}

\smallhead{A finite-support implementation.}
The upper bounds count queries. For example, the common pool can require certification and decoding on $5^r$ directions even at polynomial query count. This is avoidable in regimes I and II. For a concrete computation model suppose the public law is given as a table of $N$ distinct inputs of positive mass. Count real arithmetic, independent Gaussian and table sampling, and polynomial-size spectral decompositions, ranks and bounded linear feasibility problems as available operations. Under these conventions the regime-II separation admits a randomized construction with polynomial preprocessing and evaluation in $(N,d,k,1/\eps)$ at fixed $B$. We give details because exact averaging of a hat matrix by enumeration can itself take exponential time.

For $J$ independent backgrounds of length $k-2$, average the corresponding kernels of Lemma~\ref{l:factor} using the same background on all $N^2$ pairs per draw. Represent each matrix with entries weighted by $\sqrt{p_xp_z}$, calling the average $\widehat K$. Each draw is positive semidefinite of trace at most $k/2$ and has diagonal bounded by $kp_x/2$. Independently use $J$ backgrounds of length $k-1$ to estimate $a$ by $\widehat a$. By independence and the Frobenius bound by trace,
\[
 \E\|\widehat K-K\|_F^2\le k^2/(4J),\qquad
 \E\|\widehat a-a\|_{L^2(P_X)}^2\le1/J.
\]
Take $J=C_B k^2/\eps^2$ rounded up, with $C_B$ large. Except with probability $1/48$, both the first norm and $B$ times the second are at most $\delta=\eps/128$, by Markov. Thus the off-position quadratic changes by at most $\delta$ since the vector of conditional means weighted by $\sqrt{p_x}$ has norm at most one. The diagonal contribution also changes by at most $\delta$, since $\E e^4\le B^2$. On this event $\widehat K/(1+\delta)$ is a contraction. Its rows give features by spectral factorization and division by $\sqrt{p_x}$ as before. Use $O(k/\eps)$ retained coordinates and undo the known scaling on output.

For Lemma~\ref{l:kashin} draw the Gaussian frame rather than searching for a fixed one. Increase the oversampling constant to make the total failure probability of the frames below $1/48$. Solve one bounded linear feasibility problem per public atom for the normalized feature, then multiply its coefficients by $e/B$ at evaluation. Abort on detected infeasibility. The direct method uses $O(k/\eps)$ tests. Alternatively the projected construction uses $O(\eps^{-2})$ tests in regime II, and rounding is coordinatewise. Either method uses at most one follow-up. Constant error slack is obtained by running the estimators at a smaller constant multiple of $\eps$ and decreasing the allowed tolerance constant accordingly. The failure probabilities still sum to less than $1/3$. In contrast, the one-round lower bound places no limit on computation. This comparison does not give a bit bound for ill-conditioned data, a deterministic polynomial construction of the frame, or a polynomial procedure for an arbitrary representation of a Borel law.

\smallhead{An audit with private labeled data.}
Consider an audit of expected in-sample overfitting for a given cohort size $k$. Suppose the design law, population fit and residual scale are public independently of the private rows. The exact release of the latter quantities from private labels would require its own justification. For $q$ tests in total and one or two rounds, take independent disjoint batches of $n$ labeled observations per round. To illustrate a sufficient implementation of the bounded-error oracle, add independent Laplace noise of scale $2q/(n\alpha)$ to each empirical mean, where $\alpha>0$ is a privacy parameter~\cite{dr}. Under row replacement the vector of means changes by at most $2q/n$ in $\ell_1$. Conditional on past answers and fixed analyst randomness, only one round's density factor can change in the likelihood ratio for a neighboring sample. Hence the transcript is $(\alpha,0)$-differentially private. Fresh batches give conditional Hoeffding bounds even at round two. Together with Laplace tails, simultaneous error at most $\tau$ holds with probability at least $1-\delta$ if
\[
 n\ \ge\ C\log(4q/\delta)\left(\tau^{-2}+\frac{q}{\alpha\tau}\right).
\]
This sufficient sample count can be large. It is separate from query complexity and does not characterize optimal private estimation. Reusing samples is another problem~\cite{adaptive}. Random privacy noise also need not act as a worst-case adversary under repeated tests.

\begin{proposition}[One-bit answers]
A known noiseless threshold strictly inside the query range simulates any bounded mean to accuracy $\delta$ in $O(\log(2/\delta))$ comparisons. For a threshold at zero with adversarial jitter of radius $\tau$, $\mathrm{STAT}(\tau)$ simulates each comparison with one call. Conversely such comparisons give accuracy $O(\tau)$ with logarithmically many calls when $0<\tau<1/4$.
\end{proposition}
\begin{proof}
A fixed tolerance means a worst-case error on every bounded average. It does not mean an exact rounding rule with known thresholds. Suppose a known quantizer has a detectable interior threshold $c$ and the data holder reports its exact output. To compare $\E f$ with $b\in[-1,1]$, query the function
\[
 c+\tfrac12(1-|c|)(f-b).
\]
It stays in $[-1,1]$. Reading the side of the threshold compares the desired mean with $b$, with ties harmless for bisection. Even a one-bit threshold therefore simulates an average to tolerance $\delta$ in $O(\log(2/\delta))$ adaptive comparisons. Related use of adaptive thresholds appears in one-bit sensing~\cite{onebit}. The absolute barrier of Section~\ref{s:barrier} cannot be transferred to this quantizer. The simulation assumes unrestricted precision in choosing the tests.

For jitter, compare a $\mathrm{STAT}(\tau)$ answer directly with zero. Its sign is a valid jittered sign. Conversely query $(f-b)/2$ at threshold zero and retain the indicated half interval enlarged by $2\tau$ at the cut. If the old width is $w$ the next is at most $w/2+2\tau$. A known fixed rounding map and adversarial jitter are therefore different observation models.
\end{proof}

\section{What the bounds leave open}

For absolute tolerance the exact orders in Theorem~\ref{t:main} hold through the two-round window even when $k$ grows faster than every polynomial in $1/\eps$. Outside the stated windows the logarithmic estimates do not settle sharp polynomial factors. The feasibility thresholds for both oracles carry constant-factor uncertainty. For variance-sensitive queries Theorem~\ref{t:response} leaves a gap for superpolynomial $B$. Theorem~\ref{t:allv} matches exponents in intermediate dimensions but can leave a logarithmic gap if $d<k$ grows slower than every power of $1/\eps$ and \eqref{e:rank} fails. Section~\ref{s:timing} gives the scalar counts under explicit timing rules and the one-feature sample-size obstruction. Open questions include the sharp sample condition in growing dimension and the randomized adaptive count when the oracle sees the entire seed before answering. Efficient computation for implicit public designs and the cost of accurate disclosures are separate questions.

\appendix
\section{Checks of the multiscale and projection arguments}\label{a:checks}

These are diagnostics of identities and possible failure modes. The original checks follow in Section~\ref{s:checks}. Protocols, code, and row-level outputs accompany the paper.

\smallhead{Multiscale obstruction.}
Use $J=1,\ldots,7$, $B=1,2$, $k=B^2 4^J$ and $t=1/(4\cdot 2^J)$ in the multiscale table. Integrate reciprocal denominators using $1/v=\int_0^\infty e^{-uv}\,du$ for $v>0$. Evaluating the difference of the two complete gains and evaluating the positive mixed differences separately agreed to within $10^{-13}$ in all 14 cells. Direct batch enumeration at $k=4$ agreed to within $10^{-13}$. The gap divided by $t$ ranged from $.0915$ to $.1776$ after outward rounding. For the small-$k$ two-atom diagonal construction we also checked the gain formula against binomial sums at $B=3$, $k=2,\ldots,8$ and $\theta=1/4,1/2,3/4$.

For each order of the two laws $P,Q$ maximize
\[
 \frac{|Pf-Qf|}{\sqrt{Pf(1-Pf)}}\qquad(0\le f\le1,\quad 0<Pf<1).
\]
Fixing $Pf$ gives a fractional knapsack problem for $Qf$. Sort by likelihood ratio and check cumulative sums. Between vertices the numerator is affine up to an absolute value and the denominator is concave, so endpoint bounds suffice. Complements cover the reverse ordering of atoms. Enumeration of every indicator on the sign-aggregated table agreed at $B=1$, $J=1,2$. The larger score of the two laws, multiplied by $B\sqrt J/t$, ranged from $.578$ to $.864$ after outward rounding. This score ignores the $1/M$ floor and therefore bounds distinguishability from above after multiplying the unnormalized score by $\sqrt M$.

\smallhead{A follow-up on projected directions.}
Take uniform coordinate features $\sqrt k\,e_i$ with binary conditional means $.7(-1)^i$. Simultaneously signing the feature and label leaves the tested products unchanged. Use $\eps=k^{-1/3}$, $s=\lceil k^{2/3}\rceil$, 12 projections per size, and perturb the reconstructed projected mean by $\sqrt\eps/4$. Try both signs of the radial, individual row, centroid and four Gaussian directions. For each method separately take the worst absolute error on this menu. Apply an additional adverse directional error of $\eps/32$ before doubling in the correction, using $T=1/\eps$. The rounded version takes the grid of Proposition~\ref{p:project}. Table~\ref{tab:project} shows averages. The rounded method's maximum over the menu never exceeded the plug-in maximum in these 36 draws. These illustrative constants and the finite perturbation menu do not implement the full oracle game. The perturbation ball relaxes the requirement of attainability by scalar answer errors.
\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$k$ & Projection only & Plug-in & Correction & Rounded & Clipping bias\\
\midrule
256 & .05522 & .20103 & .06488 & .06497 & .00298\\
1,024 & .05587 & .16566 & .06372 & .06377 & .00003\\
4,096 & .04050 & .12681 & .04505 & .04508 & .00000\\
\bottomrule
\end{tabular}
\caption{Mean absolute errors and mean maximal absolute directional clipping bias before rounding. Projection alone is noiseless and has no row clipping. Seed 482163.}\label{tab:project}
\end{table}

\smallhead{Noise in the common pool.}
Repeat the sine simulation of Section~\ref{s:checks} at 4,096 features per group with seed 482164. Allow every test to have adversarial error $.001$. The positive weights make each worst absolute directional error equal to the noiseless absolute error plus $.001$ times the sum of rescaled weights. Taking the maximum over 128 directions commutes with this supremum. A single perturbation need not maximize all directions at once. At shifts $.5,1,2$ the maxima rose from $.01516,.01410,.02833$ to $.02662,.01986,.03127$, respectively. A larger shift can reduce sensitivity to answer errors while increasing the original approximation error.

\smallhead{Projected sine tests.}
To check the different variance argument of Proposition~\ref{p:log}, use the coordinate example with $k=64,256,1024$, $R=\sqrt{k}$, $s=24$, four sketches per size and 16 sampled directions per sketch. Use nine groups of 512 projected queries at shifts $.5,1,2$ and tolerance $.001/R$ (seed 482165). The empirical fourth moment of $F_g$ times $R^4$, averaged over sketches, was $.00612,.00294,.00650$ respectively. At these small group sizes the largest rescaled error of the pooled shift average relative to the analytic sine target reached $.214$. The maximum absolute directional error of the median decoder against the projected linear form was $.1032$ before noise and $.1042$ at adverse endpoints. The endpoint computation is exact for each direction because the weights and the median operation are monotone. Full-net accuracy and simultaneous high probability are not tested by these small samples.

\section{A bounded prior for adaptive measurements}\label{a:cube}
For the randomized converse, choosing an unseen vertex separately for each random seed would not produce a single hard law. We give a common bounded prior. The key step is to split a hidden vector into two independent latent vectors and even allow the analyst separate answers about them.

\begin{lemma}[Squared norm on a cube]\label{lem:cube}
There are absolute $c_1,c_2>0$ such that for all sufficiently large $n$, any randomized algorithm using at most $n/8$ adaptive exact linear measurements of $\theta\in[-1,1]^n$ must, on some input, estimate $\|\theta\|^2/n$ with absolute error at least $c_1/\sqrt n$ with probability at least $c_2$.
\end{lemma}

\begin{proof}
Let $U,V$ be independent, with iid coordinates of density
\[
 f(t)=\cos^2(\pi t/2)\,\ind_{\{|t|\le1\}},
 \qquad \theta=(U+V)/2 .
\]
For any query allow one separate linear observation of each vector. This suffices to simulate an answer on $\theta$. Condition throughout on the algorithm's random seed. After $q$ steps, conditional on the enlarged transcript, the two vectors remain independent and each has density proportional to the original product density on an affine slice of dimension at least $n-q$.

Here is a justification for adaptive rows. At each step condition first on the previous transcript. The two query directions are now fixed. For each factor, if the projection onto its current tangent space is zero then its answer is already known. Otherwise take one orthonormal coordinate along that projected direction. Conditioning fixes the coordinate, with constant Jacobian on this slice. The residual density is just the restriction of the previous one, up to normalization. The two separate answers preserve the product structure. Iterating proves the assertion for almost every transcript, including dependent or repeated queries.

\smallhead{Curvature of the conditional law.}
Consider one of the two slices. Let $P$ denote orthogonal projection onto its tangent space. The conditional score, meaning the derivative along the slice of the log density, is the projection $P s(u)$ of the original score with coordinates $s_i(u)=-\pi\tan(\pi u_i/2)$. Let $J$ be its conditional second-moment matrix. By the tower property and contraction under projection,
\[
 \E\tr J\le\E\|s(U)\|^2=n\pi^2 .
\]
The identity follows from $\int_{-1}^1\sin^2(\pi t/2)\,dt=1$. The same estimate holds for $V$. By Markov's inequality, with probability at least $3/4$ both conditional traces are at most $8\pi^2 n$.

For any unit tangent vector $a$, integration by parts on the slice gives
\[
 \E\big[\langle a,U-\E[U\mid\mathcal T]\rangle
                 \langle a,P s(U)\rangle\mid\mathcal T\big]=-1 ,
\]
where $\mathcal T$ is the enlarged transcript. The product density extended by zero is continuously differentiable with compact support, and its boundary values vanish. This computation therefore holds on almost every slice with positive normalizing integral. If $\Sigma_U$ denotes conditional covariance, Cauchy--Schwarz gives
$(a^\T\Sigma_U a)(a^\T J a)\ge1$.

On the event of bounded trace at most $n/8$ eigenvalues of $J$ exceed $64\pi^2$. The tangent space has dimension at least $7n/8$. Hence a subspace of dimension at least $3n/4$ has covariance quadratic form bounded below by $1/(64\pi^2)$. By the min--max principle at least that many eigenvalues of $\Sigma_U$ are as large. The same is true of $\Sigma_V$. If $P_U,P_V$ project onto the corresponding covariance eigenspaces, then
\[
 \tr(\Sigma_U\Sigma_V)\ge(64\pi^2)^{-2}\tr(P_U P_V)
 \ge \frac{n}{2(64\pi^2)^2}.
\]
Indeed the two ranges intersect in dimension at least $n/2$.

\smallhead{From variance to error probability.}
Let $F=\|\theta\|^2/n$. Conditional on the transcript, put $U_0=U-\E[U\mid\mathcal T]$, $V_0=V-\E[V\mid\mathcal T]$. In the expansion of $F$ the term $U_0^\T V_0/(2n)$ is orthogonal in conditional mean square to every sum of a function of $U$ and a function of $V$. This follows by conditioning on either vector and using independence. Thus
\[
 \E\operatorname{Var}(F\mid\mathcal T)
 \ge \frac{\E\tr(\Sigma_U\Sigma_V)}{4n^2}\ge c/n.
\]
Draw $F'$ independently from the same conditional law. Then $\E(F-F')^2\ge2c/n$. Unconditionally $F$ is the average of $n$ independent bounded coordinate squares. Its fourth central moment is $O(n^{-2})$ by expansion, as terms with a singleton vanish. The same marginal bound holds for $F'$, so $\E(F-F')^4=O(n^{-2})$. Applying the second moment inequality to $(F-F')^2$ yields
$\Pp(|F-F'|\ge\sqrt{c/n})\ge c'$ for an absolute $c'>0$.
A transcript-based number cannot be closer than half that separation to both values. The two conditional laws are identical, so the error probability for $F$ alone is at least $c'/2$ at half the threshold. Averaging over seeds and then over input vectors proves the lemma.
\end{proof}

\section{A finite example and numerical checks}\label{s:checks}

\subsection{A concrete two-round readout}

For the triangle family with $n=k$ a power of two, each $u\in[-1,1]^k$ gives the bounded query $f(X,Y)=u_i\eta Y$ on plane $(i,1,\eta)$. Its answer before noise is $u^\T\theta/k$. Thus the following calculation uses only legal observables. The family indexing is assumed known, with arbitrary extension of the tests off the finite support.

Put $t=k^{-1/3}$, $\tau=t^2/2$. Query all rows of a Walsh--Hadamard matrix $W$ in the first round. If the returned vector is $b=W\theta/k+\xi$, form $z$ by clipping $W^\T b$ coordinatewise to the cube. Since $W^\T W=kI$,
\[
 \|z-\theta\|^2/k\le\|\xi\|^2\le k\tau^2.
\]
One more query in direction $z$ gives $a$ within $\tau$ of $z^\T\theta/k$. The estimate $2a-\|z\|^2/k$ therefore has error at most $k\tau^2+2\tau$ for $\|\theta\|^2/k$, at most $t/2$ for $k\ge64$. Multiplying by $\gamma$ converts this error to refitting units. This bound concerns every parameter of the specified family, without the small-constant restrictions of the general upper theorem.

For a simultaneous competitor use the pair $\sigma,(1-t)\sigma$. A common midpoint is admissible whenever the query difference is at most $2\tau$. For each fixed pair use this midpoint if possible and the respective exact means otherwise. By the sign argument of Proposition~\ref{p:lower}, the probability of any transcript difference over signs and seeds for $k+1$ simultaneous queries is at most
\[
 \min\big\{1,2(k+1)\exp(-2k\tau^2/t^2)\big\}.
\]
If this is below $1/3$, simultaneous estimation to $t/2$ in normalized squared norm is impossible at success probability $2/3$, because the target gap is $2t-t^2>t$.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$k$ & Target $t/2$ & Two-round bound & Observed error & One-round ceiling\\
\midrule
64 & .125000 & .125000 & .103516 & 1\\
512 & .062500 & .046875 & .036722 & 1\\
4,096 & .031250 & .019531 & .012791 & 1\\
32,768 & .015625 & .008789 & .005235 & .007376\\
262,144 & .007813 & .004150 & .002307 & $6.64\cdot10^{-9}$\\
\bottomrule
\end{tabular}
\caption{The middle columns concern $\|\theta\|^2/k$. Observed error is the larger of two errors on the paired inputs with common signs, independent first-round perturbations $\pm\tau$ and a final perturbation $-\tau$ (seed 482161). The last column bounds the probability of \emph{different transcripts} in the simultaneous coupling. It is a calculated bound, not a measured error or success rate. Values are rounded.}
\end{table}

\subsection{Simulating directions and checking the barrier}

For the sine tests take $n=k=12$ in Lemma~\ref{l:tri}. The support has 72 rows. Within each plane, sum the multinomial probabilities of background counts at the three vertices, aggregating all other planes into one category. Compute the two-position interactions by direct projection and form $\phi$ by spectral factorization. Use hidden coordinates alternating between $\pm0.8$ and 128 Gaussian directions normalized to unit length.

For each of three Gaussian shift lengths $\lambda\sqrt k$ and three group sizes $M$, generate eight independent groups. For a direction choose the group minimizing the larger of the $L^2(P_X)$ function error in \eqref{e:sine} and the absolute error of the mean weight from one. This choice uses only the input law. Table~\ref{tab:sine} reports exact-mean simulations with seed 482160. Increasing shift length can inflate importance-weight variation sharply. This small diagnostic tests the mechanism of group selection. It does not cover the full sphere, test worst-case answer errors, or make constructing the exponential net inexpensive.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
Shift length & $M=256$ & $M=1024$ & $M=4096$ & Directional MAE at 4096\\
\midrule
0.5 & .02880 & .01534 & .00759 & .00460\\
1 & .05035 & .02549 & .01191 & .00397\\
2 & .20024 & .13782 & .05677 & .00652\\
\bottomrule
\end{tabular}
\caption{The three middle columns give the largest selected discrepancy over the 128 directions. The last column compares the simulated linear forms with $u^\T y$ after rescaling, including the sine approximation error. Each group size uses $8M$ shared scalar test functions.}\label{tab:sine}
\end{table}

For \eqref{e:gap}, we tested 14 cells with $u=1/2$, including every $2\le k<8$ and $k=m,16m$ for $m\in\{8,16,64,256\}$. The check integrated the reciprocal denominators using Laplace transforms of the background energies. It separately computed the fitted gain on each law by expanding the square of the sum of signed coordinate--response products and integrating over the total energy. The gap calculations differed by less than $3\cdot10^{-14}$. For the seven cells with $k\le8$ we also enumerated all magnitude lists and applied the actual batch projector, obtaining maximum absolute discrepancy below $10^{-14}$. At $m=256$ the observed gaps multiplied by $\sqrt m/u$ were $.02529$ and $.02535$ for one and sixteen axes respectively. These checks exercise the normalization and the repeated-row contribution. The proofs provide the uniform guarantees.

\end{document}